\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Three-edge tests for variable orders on Bruhat intervals},pdfauthor={Fereydoun Memarzanjany},pdfsubject={Combinatorics},pdfkeywords={Bruhat intervals, Coxeter groups, Kazhdan--Lusztig polynomials, reflection orders, moment graphs, local cohomology, Coxeter Chow rings}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\HH}{\operatorname{Hilb}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\res}{\operatorname{res}}
\newcommand{\Supp}{\operatorname{Supp}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\depth}{\operatorname{depth}}
\newcommand{\htp}{\operatorname{ht}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Rt}{\widetilde{R}}

\newcommand{\CHt}{\widetilde{\mathrm{CH}}}

\begin{document}
\title[Three-edge tests on Bruhat intervals]{Three-edge tests for variable orders on Bruhat intervals}
\author{Fereydoun Memarzanjany}

\date{2 January 2027}

\begin{abstract}
Order the incident edges at each vertex of a Bruhat interval in an arbitrary Coxeter system so that the later-edge count identity holds on every full relative dihedral interval. We prove that the decreasing-path polynomials equal the normalized Kazhdan--Lusztig $R$-polynomials in all degrees on every subinterval if and only if their cubic coefficients agree on every subinterval, equivalently when every terminal outgoing kernel for each subinterval's own top sheaf is graded free. Any minimal failing subinterval has odd rank and strictly positive cubic excess. In finite simply laced type, exactness reduces to excluding non-consecutive top pairs on eight-cycles of three-edge paths, giving a four-value test in symmetric groups. An explicit order in $S_5$ passes all $181$ relative dihedral tests and all $238$ proper pairs yet fails at rank five, showing ambient rank-three tests fail. A conditional path-degree variance test follows for framed local reflection orders.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $(W,S)$ be an arbitrary Coxeter system with length function $\ell$ and reflection set $T=\bigcup_{w\in W}wSw^{-1}$. On any Bruhat interval $[u,b]=\{x\in W\mid u\le x\le b\}$ with rank difference $d(x,z)=\ell(z)-\ell(x)$, Dyer's path theorem~\cite[Corollary~3.4]{Dyer93} expresses the normalized equal-parameter Kazhdan--Lusztig $R$-polynomials via paths in the directed Bruhat graph whose reflection labels decrease along a reflection order on the positive roots. Recent work on combinatorial invariance and Bruhat-interval cohomology replaces a global root order by edge data visible inside the interval: OpenAI's moment-graph comparison~\cite[\S\S3--6]{OpenAI26} transports a reflection order across an unlabelled poset isomorphism to an edge schedule satisfying planar later-count identities on relative dihedral intervals, flipclass theory~\cite{EM25,EMS26,EMP26} analyzes short-path configurations and crown cycles for genuine reflection orders, and Gao, Gui, Zeng, and Zhang~\cite[\S4]{GGZZ26} define vertexwise local reflection orders constrained by dihedral framings on planar coset intersections.

This paper treats the incident edge orders themselves as the variable. At each vertex $v\in[u,b]$ we choose an arbitrary total order $<_v$ on all edges of $[u,b]$ incident to $v$, assuming neither a global total order on edges, nor a dihedral framing, nor transport from a second Coxeter system. Assuming only that the later-edge count identity holds on every full relative dihedral interval contained in $[u,b]$, we ask which finite degree or subgraph tests guarantee that the decreasing-path polynomials agree with the normalized $R$-polynomials in all degrees.

Let $I$ be the finite support of a reduced word for $b$. By the subword property, $[1,b]$ is contained in the standard parabolic $W_I$, with the same order. An ambient reflection taking one of its vertices to another belongs to $W_I$ and is a reflection there by strong exchange. The defining recursions inside $W_I$ use the same simple descents and lower intervals, so give the same equal-parameter $R$- and $P$-polynomials~\cite[\S\S1--2]{KL79}, \cite[Corollary~1.4.4, Theorem~2.2.2, Proposition~2.4.1 and Theorems~5.1.1, 5.1.4]{BB05}. Use the finite-dimensional real geometric representation extended by the dual of the radical of the Tits form~\cite[Lemma~2.1]{OpenAI26}. In this nondegenerate space $V$, label every directed edge $e\colon x\to tx>x$ on the left by the positive root $\alpha_e$ of the reflection $t$.

Every two-dimensional subspace $\Pi$ spanned by roots of $W_I$ defines a maximal dihedral reflection subgroup $D=D_\Pi\le W_I$ generated by all reflections of $W_I$ whose roots lie in $\Pi$~\cite[Theorem~3.3 and Corollary~3.4]{Dyer90}, \cite[Lemma~3.1]{OpenAI26}. Each coset $Dx$ possesses a unique element $x_0\in Dx$ of minimum ambient length $\ell(x_0)$, and right translation $w\mapsto wx_0$ identifies the directed Bruhat graph and Bruhat order $\le_D$ of $D$ with the relative graph and relative order on $Dx$~\cite[Lemmas~3.1--3.2]{OpenAI26} (see also~\cite[Theorem~1.4]{Dyer91} in finite type). Relative comparability $x\le_D z$ implies ambient comparability $x\le z$; writing $d_D(x,z)=\ell_D(zx_0^{-1})-\ell_D(xx_0^{-1})$ for relative rank difference, every full relative dihedral interval
\begin{equation}\label{eq:rel-interval}
  [x,c]_D=\{z\in Dx\mid x\le_D z\le_D c\}
\end{equation}
with $x,c\in Dx\cap[u,b]$ lies entirely inside $[u,b]$, even when the ambient interval $[x,c]$ contains additional vertices outside $Dx$.

\begin{definition}\label{def:admissible}
Let $[u,b]$ be a Bruhat interval of $(W,S)$.
\begin{enumerate}
\item A \emph{variable incident order} on $[u,b]$ is a family $\sigma=(<_v)_{v\in[u,b]}$ of total orders $<_v$ on the set of directed Bruhat edges of $[u,b]$ incident to $v$ (including both incoming and outgoing edges at $v$).
\item A directed path $\pi=(x=x_0\xrightarrow{e_1}x_1\xrightarrow{e_2}\cdots\xrightarrow{e_m}x_m=z)$ in $[u,b]$ ($m\ge 0$) is \emph{$\sigma$-decreasing} if $e_{i+1}<_{x_i}e_i$ at every internal vertex $x_i$ ($1\le i<m$). Its \emph{decreasing-path polynomial} is
\begin{equation}\label{eq:q-poly}
  Q_{xz}(T)=\sum_{\substack{\pi\colon x\leadsto z\\\pi\text{ }\sigma\text{-decreasing}}}T^{|\pi|}\in\Z[T],
\end{equation}
where $|\pi|=m$ and the empty path gives $Q_{xx}(T)=1$.
\item Let $\Rt_{xz}(T)\in\N[T]$ be the normalized $R$-polynomial characterized by
\begin{equation}\label{eq:rt-def}
  q^{-d(x,z)/2}R_{xz}(q)=\Rt_{xz}(q^{1/2}-q^{-1/2})
\end{equation}
for ordinary equal-parameter $R$-polynomials $R_{xz}(q)$~\cite[\S2]{KL79}, \cite[(3.1) and Corollary~3.4]{Dyer93}, \cite[Theorem~2.2]{OpenAI26}. The family $\sigma$ is \emph{exact} on $[u,b]$ if $Q_{xz}(T)=\Rt_{xz}(T)$ for every comparable pair $u\le x\le z\le b$.
\item Given a root plane $\Pi$ with dihedral subgroup $D=D_\Pi$, endpoints $x,c\in Dx\cap[u,b]$ with $x<_D c$, and a relative outgoing edge $e\colon x\to y$ in $[x,c]_D$, set for each endpoint $v\in\{x,y\}$
\[
  h_v(e;x,c,D)=\#\{\,g\colon v\to w\text{ in }[x,c]_D\mid e<_v g\,\}.
\]
The family $\sigma$ is \emph{admissible} on $[u,b]$ if for every root plane $\Pi$, every $x,c\in D_\Pi x\cap[u,b]$ with $x<_{D_\Pi}c$, and every relative outgoing edge $e\colon x\to y$ in $[x,c]_{D_\Pi}$,
\begin{equation}\label{eq:plane}
  h_x(e;x,c,D_\Pi)-h_y(e;x,c,D_\Pi)=k_\Pi(e),\qquad
  k_\Pi(e)=\frac{d_{D_\Pi}(x,y)-1}{2}.
\end{equation}
\end{enumerate}
\end{definition}

When $d_D(x,c)=1$ we have $y=c$ and $h_x=h_y=k_\Pi(e)=0$ automatically, so~\eqref{eq:plane} is a finite system of constraints over full relative intervals $[x,c]_D$ of relative gap $d_D(x,c)\ge 2$. At $v=y$ the edge $e$ is incoming while the counted edges $g\colon y\to w$ are outgoing, so~\eqref{eq:plane} couples incoming-to-outgoing comparisons at $y$ with outgoing-to-outgoing comparisons at $x$. By Dyer~\cite[Corollary~3.4]{Dyer93} and the dihedral midpoint count~\cite[Lemma~3.7]{OpenAI26} (inverting elements to pass from right to left reflection labels and reversing the root order), every reflection order on the positive roots of $W_I$ induces an admissible and exact family on $[u,b]$.

For any element $z\in W_I$, write $A=\operatorname{Sym}(V^*)$ (or $\operatorname{Sym}(V)$ after identifying $V\simeq V^*$ via the nondegenerate extended Tits form, with root labels in degree~$1$) and let $B(z)$ denote the normalized real Braden--MacPherson sheaf on $[1,z]$~\cite[\S1]{BM01}, \cite[Theorem~2.3]{OpenAI26}. A subset $F\subseteq U_x(z)$ of the outgoing edges at $x$ in $[x,z]$ is \emph{terminal} for $<_x$ if $e\in F$ and $e<_x g$ ($g\in U_x(z)$) imply $g\in F$; its outgoing kernel in the stalk $B(z)^x$ is $L_{x,z}(F)=\ker\bigl(B(z)^x\to\bigoplus_{g\in F}B(z)^g\bigr)$.

\begin{theorem}\label{thm:main}
Let $\sigma$ be an admissible variable incident order on a Bruhat interval $[u,b]$ of an arbitrary Coxeter system $(W,S)$.
\begin{enumerate}
\item The family $\sigma$ is exact on $[u,b]$ if and only if $[T^3]Q_{xz}(T)=[T^3]\Rt_{xz}(T)$ for every comparable pair $u\le x<z\le b$.
\item If $[x,z]\subseteq[u,b]$ is minimal under inclusion among subintervals with $Q_{xz}(T)\ne\Rt_{xz}(T)$, then $d(x,z)$ is odd and
\begin{equation}\label{eq:minimal-excess}
  [T^3]\bigl(Q_{xz}(T)-\Rt_{xz}(T)\bigr)>0,\qquad
  Q_{xz}(T)>\Rt_{xz}(T)\quad\text{for all real }T>0.
\end{equation}
\item Exactness of $\sigma$ on $[u,b]$ is also equivalent to graded freeness over $A$ of every terminal outgoing kernel $L_{x,z}(F)$ for every subinterval $[x,z]\subseteq[u,b]$ and its own top sheaf $B(z)$. When $\sigma$ is exact, every scaled edge inclusion $I_e\subseteq f_e J_e$ of Lemma~\ref{lem:bound} is an equality on every subinterval.
\end{enumerate}
\end{theorem}

The mechanism behind Theorem~\ref{thm:main} combines height-one planar localization with a local-cohomology depth obstruction. In OpenAI's proof of combinatorial invariance~\cite[\S\S5--6]{OpenAI26}, edge-image inclusions are forced to be global equalities by comparing reciprocal path matrices coming from two Coxeter systems. For a single variable order $\sigma$ satisfying only~\eqref{eq:plane}, no second system or swapped-schedule reciprocity is available, and height-one localization modulo an edge label $\alpha_e$ bounds the support of a step defect $D_e=(f_eJ_e)/I_e$ below only by codimension three in $A$. The decisive observation (Lemma~\ref{lem:depth}) is that at the bottom vertex of a minimal failing subinterval, the reverse outgoing filtration runs between two graded free $A$-modules whose freeness is independent of $\sigma$: the stalk $B^u$ and the full upward kernel $L_u(U_u)$. Localizing at a minimal prime of the union of defect supports, a first defect supported strictly above height three would inject into second maximal-ideal local cohomology and persist to the final free endpoint. Proposition~\ref{prop:endpoints-sharp} tests each free endpoint separately. Remark~\ref{rem:full-dihedral} explains why checking only relative diamonds cannot replace~\eqref{eq:plane}.

In finite simply laced Coxeter systems, Theorem~\ref{thm:main} turns into a purely combinatorial graph test requiring no reference polynomials $\Rt_{xz}$. For any comparable pair $x<z$ in $[u,b]$ without a direct reflection edge $x\to z$, let $\Gamma_{xz}$ be the bipartite graph whose two parts are the first and second intermediate vertices of directed three-edge paths $x\to y_1\to y_2\to z$, with one edge $(y_1,y_2)$ for each such path. When $\Gamma_{xz}$ is an eight-cycle, its four first vertices inherit a cyclic order (unique up to reversal), and we compare them by the order $<_x$ of their edges out of $x$.

\begin{theorem}\label{thm:cycle}
Suppose $(W,S)$ is a finite simply laced Coxeter system (or that the parabolic support $W_I$ of $b$ is finite simply laced), and let $\sigma$ be an admissible variable incident order on $[u,b]$. Then $\sigma$ is exact on $[u,b]$ if and only if for every non-edge comparable pair $u\le x<z\le b$ such that $\Gamma_{xz}$ is an eight-cycle, the two $<_x$-largest among the four first edges in this graph are consecutive in the cyclic order on the four first vertices of $\Gamma_{xz}$. Every pair violating this condition contributes $+1$ to $[T^3](Q_{xz}-\Rt_{xz})$, and every other comparable pair satisfies $[T^3]Q_{xz}=[T^3]\Rt_{xz}$.
\end{theorem}

Specializing Theorem~\ref{thm:cycle} to type~$A_{n-1}$ resolves a four-value locality question for symmetric groups ($S_n$): under admissibility, testing decreasing-path polynomials after restricting to edges that permute at most four values suffices to certify exactness for all $n$ (Corollary~\ref{cor:sn-four}). By contrast, testing all subintervals of \emph{ambient} rank three fails. In Section~\ref{sec:example} we exhibit an admissible global edge order on $[12435,42513]$ in $S_5$ ($d=5$, $32$ vertices, $84$ edges) that passes all $181$ nontrivial relative dihedral equations and agrees with $\Rt$ on all $238$ proper comparable pairs---including every subinterval of ambient rank three---while yielding $Q_{12435,42513}(T)=T^5+2T^3\ne T^5+T^3=\Rt_{12435,42513}(T)$ (Proposition~\ref{prop:s5-witness}). Each of the two decreasing triples consists of relative covers in the $A_3$ subgroup on values $\{1,3,4,5\}$. One step in each crosses the fixed value~$2$, giving ambient increments $(1,3,1)$ and $(3,1,1)$ respectively. This witness also shows that count-only admissibility~\eqref{eq:plane} is strictly broader than the dihedral-framed local reflection orders of~\cite[Definition~4.3]{GGZZ26} (Remark~\ref{rem:not-framed}).

In Section~\ref{sec:chow} we apply the type-$0$ case of Lemma~\ref{lem:depth} to the lexicographic path-evaluation filtration on the equivariant Coxeter Chow ring $\CHt_{u,b}$ constructed by Gao, Gui, Zeng, and Zhang~\cite{GGZZ26}. Conditional on the cited theorems of~\cite{GGZZ26}---including their dihedral framing hypothesis---we prove that under uniform sampling over all directed Bruhat paths from $u$ to $b$, the adjusted path degree $k_\sigma$ always has mean $(d(u,b)-1)/2$, attains minimum variance if and only if its generating polynomial equals the Coxeter Chow polynomial $H_{u,b}(q)$, and otherwise exceeds the minimum variance by at least $2/\#\{\pi\}$ (Theorem~\ref{thm:variance}), a bound attained on $[1324,3412]$ in $S_4$ (Proposition~\ref{prop:variance-sharp}).

\subsection*{External inputs and scope}
Our sheaf-theoretic proofs explicitly import the moment-graph construction of Braden and MacPherson~\cite[\S1]{BM01}, the real Soergel and universal-Coxeter character theorems of Elias--Williamson~\cite[Theorem~1.1]{EW14} and Fiebig~\cite[Corollary~6.5, Proposition~7.1, and Theorem~9.3]{Fiebig08}, and the extended Tits realization, grading normalization, planar inversion decomposition, and ungraded plane localization of OpenAI~\cite[Lemma~2.1, Theorem~2.3, Proposition~2.4, Lemmas~3.1--3.2 and 3.7--3.8, Proposition~4.4, and Remark~4.5]{OpenAI26}. Section~\ref{sec:chow} explicitly imports Theorems~1.3--1.4, Definitions~4.1--4.3, Lemma~4.4, equations~(15)--(17), and Propositions~4.5, 4.7, and 4.8 of~\cite{GGZZ26}. We do not claim a new proof of combinatorial invariance of Kazhdan--Lusztig polynomials. Simultaneous height-one elementary divisors for arbitrary non-terminal subsets of outgoing edges form a separate study and are not treated here.

\section{Methodology}\label{sec:methodology}

The arguments below use published results and two recent preprints. We state which sheaf properties enter the proofs, and give the edge order and enumeration procedures for the finite examples.

\subsection*{Human contributions}
Fereydoun Memarzanjany directed the project and reviewed the manuscript for publication.

\subsection*{AI tools and division of work}
Three exploratory Python scripts tested local constraints on edge orders. The third asked about four-value restrictions and ambient rank-three tests. The available records do not identify all their contributors. OpenAI's Astra via Codex developed the filtration argument, cubic and freeness criteria, cycle test, $S_5$ certificate, conditional variance argument and sharpness example. It found the certificate by ordering outgoing edges and sorting the resulting constraints, and wrote the initial finite checks. The records do not specify the exact configurations of the earlier models. A separate Astra review of that text clarified the propagation of local cohomology, supplied the two endpoint examples and checked the framing obstruction and earlier flipclass results. Google Gemini~4 Carbon consolidated the draft, expanded the proofs and literature discussion and wrote a Python~3.12 verification suite. OpenAI GPT-6.3 Astra via Codex (maximum reasoning effort) reviewed that draft, independently enumerated the examples in Python, checked sources and revised the exposition, including the proof of Corollary~\ref{cor:sn-four}, the diamond counterexample in Remark~\ref{rem:full-dihedral} and the attribution of earlier results.

\subsection*{Attribution to prior literature}
Bruhat graph reconstruction, reflection subgroups, and the reflection-order path formula are due to Dyer~\cite{Dyer90,Dyer91,Dyer93}, and planar rank-two decompositions and reflection-subgroup localization in the nil-Hecke setting trace back to Dyer~\cite[(1.11.2) and \S3.16 of the manuscript]{DyerRankTwo}; see Lanini~\cite[Definitions~2.3--2.4 and Lemma~5.1]{Lanini12} for labelled moment-graph comparisons. Type-$A$ crown classifications (including the gap-five $S_4$ reduction), reflection-subgroup reductions, and residue-cycle bounds for genuine reflection orders were established by Esposito and Marietti~\cite[Theorem~7.3, Remark~7.5, and Corollary~7.6]{EM25}, Esposito, Marietti, and Stella~\cite[Lemmas~3.1 and 3.12--3.13, Theorems~5.1 and 6.10]{EMS26}, and Esposito, Marietti, and Paolini~\cite[Proposition~3.16, Remark~3.17, and Theorems~4.4--4.5]{EMP26}. Ferroni, Matherne and Vecchi established the Coxeter Chow path formula for reflection orders~\cite[Theorems~1.9 and~6.5]{FMV26}. Gao, Gui, Zeng and Zhang supply the framed-order minimum and path ideals~\cite[\S4]{GGZZ26}. Our contribution in Theorems~\ref{thm:main} and~\ref{thm:cycle} concerns variable vertexwise incident orders subject only to the full relative dihedral counts~\eqref{eq:plane}, their local-maxima cubic test, and the local-cohomology bridge from cubic agreement to all degrees.

\subsection*{Formal verification limits and data availability}
None of the new results in this manuscript (Lemma~\ref{lem:depth}, Proposition~\ref{prop:endpoints-sharp}, Theorems~\ref{thm:main}, \ref{thm:cycle}, and~\ref{thm:variance}, Corollaries~\ref{cor:lex} and~\ref{cor:sn-four}, and Propositions~\ref{prop:intrinsic-poset}, \ref{prop:s5-witness}, and~\ref{prop:variance-sharp}) has been formalized in Lean or any other proof assistant. In the external OpenAI Lean~4 release~\cite{OpenAI26}, the solution module \texttt{OAI.\allowbreak Representation\allowbreak Theory.\allowbreak Kazhdan\allowbreak Lusztig.\allowbreak Invariance} exports the theorem \texttt{OAI.\allowbreak KL\allowbreak Invariance.\allowbreak combinatorial\_\allowbreak invariance} (matching the challenge specification \texttt{Comparator\allowbreak Challenges.\allowbreak KL\allowbreak Invariance}) for ordinary unrestricted poset isomorphisms of Bruhat intervals, together with supporting formalizations of planar localization and terminal schedule kernels; we audited the statement scope of those files without performing an independent Lean kernel replay here. Table~\ref{tab:s5-order} gives the complete $84$-edge certificate. Section~\ref{sec:checks} gives the algorithms for checking the finite assertions without the private search or verification code.

\section{A local-cohomology filtration bound and its two free endpoints}\label{sec:filtration}

Let $A=k[x_1,\dots,x_N]$ be a polynomial ring in $N\ge 0$ variables of degree~$1$ over a field~$k$. Unless stated otherwise, modules are finitely generated over~$A$. Fix $c\in\{0,1\}$. We say that an $A$-module $J$ is \emph{of type~$0$} if $J$ is free over~$A$, and \emph{of type~$1$} if $J$ is free over $A/(\alpha)$ for some nonzero homogeneous linear form $\alpha\in A_1$, which is allowed to vary from one module to another; in both types the zero module is permitted.

\begin{lemma}\label{lem:depth}
Let $K_0\supseteq K_1\supseteq\cdots\supseteq K_s$ ($s\ge 1$) be finitely generated $A$-modules such that both endpoints $K_0$ and $K_s$ are free $A$-modules, allowing the zero module. Fix $c\in\{0,1\}$, and suppose that for each $1\le i\le s$ there is an $A$-linear injection $I_i=K_{i-1}/K_i\hookrightarrow J_i$ into a finitely generated $A$-module $J_i$ of type~$c$, with quotient $D_i=J_i/I_i$. Then every minimal prime ideal $\mathfrak{p}$ of $\Supp_A\bigl(\bigoplus_{i=1}^s D_i\bigr)=\bigcup_{i=1}^s\Supp_A(D_i)$ satisfies
\[
  \htp(\mathfrak{p})\le c+2.
\]
\end{lemma}

\begin{proof}
Let $\mathfrak{p}$ be minimal under inclusion in $\Supp_A\bigl(\bigoplus_{i=1}^s D_i\bigr)$, and localize at $\mathfrak{p}$. Set $R=A_{\mathfrak{p}}$, $\mathfrak{m}=\mathfrak{p}A_{\mathfrak{p}}$, and $n=\dim R=\htp(\mathfrak{p})$, and write $M_{\mathfrak{p}}$ without subscript when no confusion arises, denoting local cohomology with support in $\{\mathfrak{m}\}$ by $H^j=H^j_{\mathfrak{m}}(-)$. By minimality of $\mathfrak{p}$ in the union of supports, every localized defect $(D_i)_{\mathfrak{p}}$ has support contained in $\{\mathfrak{m}\}$ and therefore finite length over~$R$, while $(D_{i_0})_{\mathfrak{p}}\ne 0$ for at least one index $i_0\in\{1,\dots,s\}$. In particular $H^0((D_i)_{\mathfrak{p}})=(D_i)_{\mathfrak{p}}$ and $H^j((D_i)_{\mathfrak{p}})=0$ for all $j\ge 1$.

Suppose for contradiction that $n\ge c+3$. Because $A$ is regular, $R$ is a regular local ring of dimension $n\ge 3$. By the regular-sequence depth characterization of local cohomology~\cite[Tags~\texttt{00NQ} and~\texttt{0AVY}]{Stacks}, every nonzero free $R$-module has depth $n\ge 3$, so both free endpoints satisfy
\begin{equation}\label{eq:endpoint-vanishing}
  H^j((K_0)_{\mathfrak{p}})=H^j((K_s)_{\mathfrak{p}})=0\qquad\text{for }j\in\{0,1,2\}.
\end{equation}
For each $1\le i\le s$, the localized module $(J_i)_{\mathfrak{p}}$ is either zero or free over~$R$ (when $c=0$, of dimension $n\ge 3$) or else $c=1$, $\alpha_i\in\mathfrak{p}$, and $(J_i)_{\mathfrak{p}}$ is nonzero and free over $R/\alpha_i R$; since $\alpha_i\in A_1\setminus\{0\}$ is a regular parameter in the regular local ring~$R$ (or more generally since $A/(\alpha_i)$ is a polynomial ring so $(A/(\alpha_i))_{\mathfrak{p}/(\alpha_i)}=R/\alpha_i R$ is regular local of dimension $n-1\ge 3$), $\depth_R((J_i)_{\mathfrak{p}})=n-c\ge 3$ whenever $(J_i)_{\mathfrak{p}}\ne 0$. Hence $H^j((J_i)_{\mathfrak{p}})=0$ for $j\in\{0,1,2\}$ and every $1\le i\le s$.

Applying $H^*$ to the short exact sequence $0\to (I_i)_{\mathfrak{p}}\to (J_i)_{\mathfrak{p}}\to (D_i)_{\mathfrak{p}}\to 0$ yields, for every $1\le i\le s$,
\begin{equation}\label{eq:quotient-lc}
  H^0((I_i)_{\mathfrak{p}})=0,\qquad
  H^1((I_i)_{\mathfrak{p}})\simeq (D_i)_{\mathfrak{p}},\qquad
  H^2((I_i)_{\mathfrak{p}})=0.
\end{equation}
Next apply $H^*$ to $0\to (K_i)_{\mathfrak{p}}\to (K_{i-1})_{\mathfrak{p}}\to (I_i)_{\mathfrak{p}}\to 0$. From $H^0((I_i)_{\mathfrak{p}})=0$ we obtain an injection $H^1((K_i)_{\mathfrak{p}})\hookrightarrow H^1((K_{i-1})_{\mathfrak{p}})$ for each $1\le i\le s$. Since $H^1((K_0)_{\mathfrak{p}})=0$ by~\eqref{eq:endpoint-vanishing}, induction on~$i$ gives $H^1((K_i)_{\mathfrak{p}})=0$ for every $0\le i\le s$. Combining $H^1((K_{i-1})_{\mathfrak{p}})=0$ with $H^2((I_i)_{\mathfrak{p}})=0$ in the same long exact sequence produces a short exact sequence
\begin{equation}\label{eq:step-ses}
  0\longrightarrow (D_i)_{\mathfrak{p}}\longrightarrow H^2((K_i)_{\mathfrak{p}})\longrightarrow H^2((K_{i-1})_{\mathfrak{p}})\longrightarrow 0
\end{equation}
for every $1\le i\le s$. Summing lengths over~$R$ from $H^2((K_0)_{\mathfrak{p}})=0$ gives
\[
  \operatorname{length}_R H^2((K_s)_{\mathfrak{p}})=\sum_{i=1}^s\operatorname{length}_R((D_i)_{\mathfrak{p}})\ge\operatorname{length}_R((D_{i_0})_{\mathfrak{p}})>0,
\]
contradicting $H^2((K_s)_{\mathfrak{p}})=0$ in~\eqref{eq:endpoint-vanishing}. Thus $n\le c+2$.
\end{proof}

Both free-endpoint hypotheses in Lemma~\ref{lem:depth} are necessary; dropping either one permits nonzero defects supported strictly at the homogeneous maximal ideal in arbitrarily large dimension.

\begin{proposition}\label{prop:endpoints-sharp}
Fix $c\in\{0,1\}$ and any integer $N\ge c+3$, let $A=k[x_1,\dots,x_N]$ with homogeneous maximal ideal $\mathfrak{m}=(x_1,\dots,x_N)$ of height~$N$, and put $J=A$ if $c=0$ or $J=A/(x_N)$ if $c=1$, together with $I=\mathfrak{m}J\subset J$.
\begin{enumerate}
\item Taking $s=1$, $K_0=I$, and $K_1=0$ gives a filtration whose final endpoint $K_1$ is free while $K_0$ is not free over~$A$, with $K_0/K_1=I\hookrightarrow J$ with target of type~$c$ and defect $D_1=J/I\simeq A/\mathfrak{m}\simeq k$ having $\Supp_A(D_1)=\{\mathfrak{m}\}$ of height $N\ge c+3$.
\item Choosing a homogeneous free cover $\pi\colon F\twoheadrightarrow I$ (for instance $F=A(-1)^{N-c}$) and setting $s=1$, $K_0=F$, and $K_1=\ker(\pi)$ gives a filtration whose initial endpoint $K_0$ is free while $K_1$ is not free over~$A$, again with $K_0/K_1\simeq I\hookrightarrow J$ with target of type~$c$ and defect $D_1\simeq k$ supported solely at height $N\ge c+3$.
\end{enumerate}
\end{proposition}

\begin{proof}
In both parts $J$ has type~$c$ and $J/I=J/\mathfrak{m}J\simeq A/\mathfrak{m}\simeq k$, whose unique associated and minimal prime is $\mathfrak{m}$ of height $N\ge c+3$. Localizing at $\mathfrak{m}$, equations~\eqref{eq:quotient-lc} hold verbatim because $\dim A_{\mathfrak{m}}-c=N-c\ge 3$, so $H^1_{\mathfrak{m}}(I_{\mathfrak{m}})\simeq k\ne 0$. Hence $I$ is not free over~$A$ (giving~(1)), and in~(2) the exact sequence $0\to (K_1)_{\mathfrak{m}}\to F_{\mathfrak{m}}\to I_{\mathfrak{m}}\to 0$ gives $H^2_{\mathfrak{m}}((K_1)_{\mathfrak{m}})\simeq H^1_{\mathfrak{m}}(I_{\mathfrak{m}})\simeq k\ne 0$, showing that $K_1$ is not free over~$A$ while $K_0=F$ is free.
\end{proof}

To convert support codimension bounds into leading powers of $1-q$, we record the standard normalized Hilbert-series estimate for $\Z$-graded $A$-modules $M=\bigoplus_{j\in\Z}M_j$. Write $\HH(M;q)=\sum_{j\in\Z}(\dim_k M_j)q^j\in\Z((q))$ and
\begin{equation}\label{eq:norm-hilb}
  h(M)=(1-q)^N\HH(M;q)\in\Z[q,q^{-1}],
\end{equation}
noting that $h(M)$ lies in $\Z[q,q^{-1}]$ by taking a finite graded free $A$-resolution of~$M$. For a nonzero finitely generated graded $A$-module~$M$, set
\[
  \codim_A(\Supp_A(M))=\min\{\,\htp(\mathfrak{p})\mid \mathfrak{p}\in\Supp_A(M)\,\}.
\]

\begin{lemma}\label{lem:hilbert-order}
Let $M$ be a nonzero finitely generated $\Z$-graded $A$-module with $a=\codim_A(\Supp_A(M))$. Then $h(M;q)>0$ for every real $0<q<1$, and $h(M;q)$ vanishes at $q=1$ to order exactly~$a$: there exists an integer $e(M)\ge 1$ such that
\begin{equation}\label{eq:hilbert-leading}
  h(M;q)=e(M)(1-q)^a+O\bigl((1-q)^{a+1}\bigr)\qquad\text{as }q\to 1.
\end{equation}
In particular, if $D_1,\dots,D_s$ are finitely generated $\Z$-graded $A$-modules such that every minimal prime of $\bigcup_{i=1}^s\Supp_A(D_i)$ has height~$a$ (when the union is nonempty), then either $D_1=\cdots=D_s=0$ or $\sum_{i=1}^s h(D_i;q)>0$ for all $0<q<1$ with leading term $e\cdot(1-q)^a$ ($e\in\Z_{\ge 1}$) at $q=1$.
\end{lemma}

\begin{proof}
For $0<q<1$ the series $\HH(M;q)=\sum_{j\in\Z}(\dim_k M_j)q^j$ converges by the finite graded resolution and is strictly positive because $M\ne 0$ has finite-dimensional graded pieces bounded below in degree, and $(1-q)^N>0$, so $h(M;q)>0$. Extending scalars from $k$ to an infinite field $K$ (in Sections~\ref{sec:transfer}--\ref{sec:chow} we already have $k=\R$) leaves $\dim_k M_j$, $h(M;q)$, and $\codim_A(\Supp_A(M))=N-\dim M$ unchanged. Over $A_K=K[x_1,\dots,x_N]$, choose a finite graded filtration $0=M^{(0)}\subset M^{(1)}\subset\cdots\subset M^{(r)}=M\otimes_k K$ whose quotients $M^{(t)}/M^{(t-1)}\simeq (A_K/\mathfrak{p}_t)(-d_t)$ are shifted homogeneous prime quotients with $\mathfrak{p}_t\in\Supp_{A_K}(M\otimes_k K)$. Each $\mathfrak{p}_t$ has $\dim(A_K/\mathfrak{p}_t)=N-\htp(\mathfrak{p}_t)\le N-a$, with equality for at least one~$t$ (namely whenever $\mathfrak{p}_t$ is a minimal prime of height~$a$). By graded Noether normalization over the infinite field~$K$, $B_t=A_K/\mathfrak{p}_t$ is a finite graded module of positive generic rank $r_t\ge 1$ over a polynomial subring $P_t=K[y_1,\dots,y_{N-\htp(\mathfrak{p}_t)}]$ generated in degree~$1$. Choosing a homogeneous $P_t$-linearly independent family of size~$r_t$ in~$B_t$ gives an exact sequence $0\to\bigoplus_{l=1}^{r_t}P_t(-m_{t,l})\to B_t\to T_t\to 0$ with $T_t$ a torsion $P_t$-module of Krull dimension strictly less than $\dim B_t$. By induction on Krull dimension, $(1-q)^{\dim B_t}\HH(T_t;q)$ vanishes at $q=1$, so
\begin{align*}
  h\bigl((A_K/\mathfrak{p}_t)(-d_t);q\bigr)
  &=q^{d_t}(1-q)^{\htp(\mathfrak{p}_t)}\bigl(r_t+O(1-q)\bigr)\\
  &=r_t(1-q)^{\htp(\mathfrak{p}_t)}+O\bigl((1-q)^{\htp(\mathfrak{p}_t)+1}\bigr).
\end{align*}
Summing over $t=1,\dots,r$, the terms with $\htp(\mathfrak{p}_t)=a$ contribute positive integer multiples $r_t\ge 1$ of $(1-q)^a$ that cannot cancel, while terms with $\htp(\mathfrak{p}_t)>a$ contribute $O((1-q)^{a+1})$. The final assertion follows by additivity of~$h$.
\end{proof}

\section{Sheaf localization, full relative dihedral intervals, and edge comparison}\label{sec:transfer}

Fix a Bruhat interval $[u,b]$ in $(W,S)$ and pass as in Section~\ref{sec:intro} to the finite-rank standard parabolic subgroup $W_I$ generated by the support of~$b$, the nondegenerate extended real realization~$V$~\cite[Lemma~2.1]{OpenAI26}, and the graded polynomial ring $A=\operatorname{Sym}(V)$ over $\R$ with root labels in degree~$1$ and $N=\dim_\R V$.

On $[1,b]\subseteq W_I$, let $B=B(b)$ be the normalized Braden--MacPherson sheaf~\cite[\S1]{BM01}. Write $U_x$ for the set of outgoing Bruhat edges at $x$ inside $[1,b]$ (note that for every $x\in[u,b]$ these are precisely the outgoing edges at $x$ inside $[u,b]$), and for any subset $F\subseteq U_x$ define the outgoing kernel
\begin{equation}\label{eq:out-kernel}
  L_x(F)=\ker\Bigl(B^x\longrightarrow\bigoplus_{g\in F}B^g\Bigr),
\end{equation}
where $B^x\to B^g$ is the lower endpoint restriction along $g\colon x\to y_g$. By the moment-graph construction and the real Soergel character theorem~\cite[\S1]{BM01}, \cite[Theorem~1.1]{EW14}, \cite[Corollary~6.5 and Proposition~7.1]{Fiebig08}, normalized as in~\cite[Theorem~2.3 and Proposition~2.4]{OpenAI26}, the following properties hold independently of any edge order:
\begin{enumerate}
\item[(S1)] For every $x\in[1,b]$, both the stalk $B^x$ and the full upward kernel $L_x(U_x)$ are finitely generated graded free $A$-modules whose graded ranks (normalized Hilbert series) are
\begin{equation}\label{eq:endpoint-ranks}
  h(B^x;q)=P_{x,b}(q),\qquad h(L_x(U_x);q)=q^{d(x,b)}P_{x,b}(q^{-1}).
\end{equation}
\item[(S2)] For every edge $e\colon x\to y$ in $[1,b]$ with positive root label $\alpha_e\in A_1$, the edge module is $B^e=B^y/\alpha_e B^y$ and the upper restriction $\res_{y,e}\colon B^y\to B^e$ is the canonical quotient map.
\item[(S3)] Every element of $B^y$ extends to a global section of~$B$ on $[1,b]$; consequently the lower restriction $\res_{x,e}\colon B^x\to B^e$ is also surjective.
\end{enumerate}

We likewise recall the planar root-plane decomposition and ungraded localization results of~\cite[Lemmas~3.1--3.2 and 3.8, Proposition~4.4, and Remark~4.5]{OpenAI26} (building on~\cite[Theorem~1.4, finite case]{Dyer91}, \cite[(1.11.2) and \S3.16]{DyerRankTwo}, and~\cite[Theorem~9.3]{Fiebig08} for infinite dihedral planes):
\begin{enumerate}
\item[(L1)] For every directed edge $e\colon x\to y$ with label $\alpha_e$, only finitely many root planes $\Pi\ni\alpha_e$ have $k_\Pi(e)=(d_{D_\Pi}(x,y)-1)/2>0$, and
\begin{equation}\label{eq:planar-sum}
  k(e)\coloneqq\frac{d(x,y)-1}{2}=\sum_{\Pi\ni\alpha_e}k_\Pi(e).
\end{equation}
Indeed, ambient length counts positive-root inversions; give each positive root $\beta$ the signed weight $\mathbf{1}_{y^{-1}\beta<0}-\mathbf{1}_{x^{-1}\beta<0}$, where $y=t_{\alpha_e}x$. The root $\alpha_e$ contributes~$1$, and the remaining positive roots partition by the planes $\Pi=\operatorname{span}(\alpha_e,\beta)$ containing $\alpha_e$, each contributing $d_{D_\Pi}(x,y)-1=2k_\Pi(e)$~\cite[Lemma~3.8]{OpenAI26}.
\item[(L2)] Let $\Pi\subset A_1$ be a two-dimensional plane spanned by roots, let $\mathfrak{p}_\Pi=\Pi A$ be the height-two prime ideal it generates, set $R=A_{\mathfrak{p}_\Pi}$, and put $K=D_\Pi x\cap[1,b]$. Then there exist nonnegative integers $m_c$ ($c\in K$) and an \emph{ungraded} isomorphism of $R$-module sheaves on the relative Bruhat graph of~$K$,
\begin{equation}\label{eq:plane-split}
  \psi\colon B_R|_K\xrightarrow{\;\sim\;}\bigoplus_{c\in K}\mathcal{O}_{c,R}^{\oplus m_c},
\end{equation}
intertwining both lower and upper restriction maps on every relative edge in~$K$. Here $\mathcal{O}_{c,R}$ is the rank-one dihedral model sheaf having stalk $R$ at each $a\in K$ with $a\le_{D_\Pi}c$, stalk $0$ elsewhere on~$K$, edge module $R/\alpha_g R$ on each relative edge $g\colon a\to a'$ with $a'\le_{D_\Pi}c$, and canonical quotient maps $R\to R/\alpha_g R$ at both endpoints of~$g$.
\item[(L3)] In a single model $\mathcal{O}_{c,R}$, for any vertex $v\le_{D_\Pi}c$ and any subset $H$ of outgoing edges at $v$ in~$[1,b]$, edges in $H$ whose labels lie outside $\Pi$ have unit labels in~$R$ (hence zero localized edge modules), whereas edges $g\colon v\to w$ in $H$ with $\alpha_g\in\Pi$ are supported in $\mathcal{O}_{c,R}$ if and only if $w\le_{D_\Pi}c$, and their labels are pairwise nonassociate primes in the regular local unique factorization domain~$R$. Therefore the localized outgoing kernel of $H$ at $v$ inside $\mathcal{O}_{c,R}$ is the principal ideal generated by $\prod\{\alpha_g\mid (g\colon v\to w)\in H,\;\alpha_g\in\Pi,\;w\le_{D_\Pi}c\}$~\cite[Remark~4.5]{OpenAI26}.
\end{enumerate}

Now fix an admissible variable incident order $\sigma=(<_v)_{v\in[u,b]}$. Given an edge $e\colon x\to y$ in $[u,b]$ with label $\alpha=\alpha_e$, define the strictly later outgoing edge sets at its two endpoints by
\begin{equation}\label{eq:later-sets}
  F_e=\{\,g\in U_x\mid e<_x g\,\},\qquad
  G_e=\{\,g\in U_y\mid e<_y g\,\},
\end{equation}
and set $C=A/(\alpha)$ together with the edge images
\begin{equation}\label{eq:edge-images}
  I_e=\res_{x,e}L_x(F_e)\subseteq B^e,\qquad
  J_e=\res_{y,e}L_y(G_e)\subseteq B^e.
\end{equation}
For each root plane $\Pi\ni\alpha$ with $k_\Pi(e)>0$, choose one root $\beta_\Pi\in\Pi$ linearly independent of~$\alpha$, write $\overline{\beta}_\Pi\in C_1$ for its residue modulo~$\alpha$, and define the homogeneous polynomial of degree $k(e)=(d(x,y)-1)/2$ in~$C$ by
\begin{equation}\label{eq:fe-scalar}
  f_e=\prod_{\substack{\Pi\ni\alpha\\k_\Pi(e)>0}}\overline{\beta}_\Pi^{\,k_\Pi(e)}\in C_{k(e)}.
\end{equation}

\begin{lemma}\label{lem:bound}
Let $\sigma$ be admissible on $[u,b]$ and let $e\colon x\to y$ be a directed edge in $[u,b]$ with label $\alpha=\alpha_e$. If the later outgoing kernel $L_y(G_e)$ at the upper endpoint~$y$ is graded free over~$A$, then:
\begin{enumerate}
\item $J_e\simeq L_y(G_e)/\alpha L_y(G_e)$ is a graded free $C$-module of rank $P_{y,b}(1)$, and $f_e J_e$ is a graded free $C$-submodule of $B^e$ of full generic rank;
\item $I_e\subseteq f_e J_e$ globally inside $B^e$; and
\item the quotient $D_e=(f_e J_e)/I_e$ is either zero or has support of codimension at least~$3$ in~$A$.
\end{enumerate}
\end{lemma}

\begin{proof}
We follow the localization comparison of~\cite[Proposition~5.2]{OpenAI26}, tracking where full relative dihedral admissibility enters. Every edge $g\in G_e$ at $y$ is distinct from the incoming edge~$e$, so its root label $\alpha_g$ is nonproportional to~$\alpha$ and $\alpha$ acts injectively on $B^g=B^{y_g}/\alpha_g B^{y_g}$. Hence if $w\in B^y$ satisfies $\alpha w\in L_y(G_e)$, then $\alpha\res_{y,g}(w)=\res_{y,g}(\alpha w)=0$ in $B^g$ for all $g\in G_e$, forcing $\res_{y,g}(w)=0$ and $w\in L_y(G_e)$. Thus $L_y(G_e)\cap\alpha B^y=\alpha L_y(G_e)$, so by~(S2) the upper restriction induces a graded $C$-linear isomorphism
\[
  L_y(G_e)/\alpha L_y(G_e)\xrightarrow{\;\sim\;}\frac{L_y(G_e)+\alpha B^y}{\alpha B^y}=J_e\subseteq B^e.
\]
Since $L_y(G_e)$ is graded free over~$A$, $J_e$ is graded free over~$C$. Moreover, by~(S3) $\res_{x,e}$ and $\res_{y,e}$ map $B^x$ and $B^y$ onto $B^e$, and multiplying a preimage of any element of $B^e$ by $\prod_{g\in F_e}\alpha_g$ (at~$x$) or $\prod_{g\in G_e}\alpha_g$ (at~$y$) places it in $L_x(F_e)$ or $L_y(G_e)$. Because distinct edges incident to a vertex have nonproportional root labels, both products reduce modulo~$\alpha$ to nonzero homogeneous polynomials $\overline{p}_{F_e},\overline{p}_{G_e}\in C\setminus\{0\}$ satisfying $\overline{p}_{F_e}B^e\subseteq I_e\subseteq B^e$ and $\overline{p}_{G_e}B^e\subseteq J_e\subseteq B^e$. Since $f_e\in C_{k(e)}$ is also a product of nonzero linear forms in the domain~$C$, $f_e\ne 0$, and therefore $I_e$, $J_e$, and $f_e J_e$ all have full generic rank $\operatorname{rank}_C B^e=P_{y,b}(1)$, proving~(1).

If $\dim C=0$ (so $N=1$ and $C=\R$ is a field), full generic rank immediately gives $I_e=f_e J_e=B^e$ and $D_e=0$. Assume $\dim C=N-1\ge 1$, and let $\mathfrak{q}$ be any height-one prime ideal of the polynomial ring~$C$. If $\mathfrak{q}$ contains neither $f_e$ nor any reduced root label $\overline{\alpha}_g$ ($g\in F_e\cup G_e$), then $\overline{p}_{F_e}$, $\overline{p}_{G_e}$, and $f_e$ are units in $C_{\mathfrak{q}}$, so $(I_e)_{\mathfrak{q}}$, $(J_e)_{\mathfrak{q}}$, and $(f_e J_e)_{\mathfrak{q}}$ all coincide with $(B^e)_{\mathfrak{q}}$. Otherwise $\mathfrak{q}=(\overline{\beta})$ for some root $\beta$ independent of~$\alpha$, and its preimage in~$A$ is the height-two plane prime $\mathfrak{p}_\Pi=\Pi A$ for $\Pi=\operatorname{span}(\alpha,\beta)$. Put $R=A_{\mathfrak{p}_\Pi}$ and $\overline{R}=R/\alpha R\simeq C_{\mathfrak{q}}$, a discrete valuation ring in which every root in $\Pi\setminus\R\alpha$ reduces to a uniformizer times a unit.

Set $K=D_\Pi x\cap[1,b]$ and choose the ungraded sheaf decomposition $\psi$ of~\eqref{eq:plane-split} from~(L2). The edge $e\colon x\to y$ lies in~$K$ and is supported in $\mathcal{O}_{c,R}$ precisely when $y\le_{D_\Pi}c$; its edge component is a single $\overline{R}$-linear isomorphism
\[
  \psi_e\colon (B^e)_{\mathfrak{q}}\xrightarrow{\;\sim\;}\bigoplus_{\substack{c\in K\\y\le_{D_\Pi}c}}\overline{R}^{\oplus m_c}.
\]
Because flat localization commutes with finite kernels and images and $\psi$ intertwines both $\res_{x,e}$ and $\res_{y,e}$, $\psi_e$ simultaneously carries $(I_e)_{\mathfrak{q}}$ and $(J_e)_{\mathfrak{q}}$ to the direct sums over $c\in K$ ($y\le_{D_\Pi}c$) of their model images $I_c,J_c\subseteq\overline{R}$. For each such top $c\in K$, relative comparability implies ambient comparability: $u\le x<_{D_\Pi}y\le_{D_\Pi}c\le b$, so $c\in D_\Pi x\cap[u,b]$ and the entire full relative dihedral interval $[x,c]_{D_\Pi}$ lies in $[u,b]$. By~(L3), the valuation of $I_c$ in $\overline{R}$ is the number $h_x(e;x,c,D_\Pi)$ of edges $g\in F_e$ belonging to $[x,c]_{D_\Pi}$, while the valuation of $J_c$ is the number $h_y(e;x,c,D_\Pi)$ of edges $g\in G_e$ belonging to $[x,c]_{D_\Pi}$. By the admissibility equation~\eqref{eq:plane} on $[x,c]_{D_\Pi}$,
\[
  h_x(e;x,c,D_\Pi)-h_y(e;x,c,D_\Pi)=k_\Pi(e).
\]
Meanwhile, every factor $\overline{\beta}_{\Pi'}$ of $f_e$ from a plane $\Pi'\ne\Pi$ is a unit in~$\overline{R}$ (since $\Pi\cap\Pi'=\R\alpha$), while the $\Pi$-factor has valuation $k_\Pi(e)$ (including $0$ when $k_\Pi(e)=0$). Thus $\operatorname{val}_{\overline{R}}(f_e)=k_\Pi(e)$ and $I_c=f_e J_c$ in every summand $c\in K$ with $y\le_{D_\Pi}c$. Applying $\psi_e^{-1}$ yields
\begin{equation}\label{eq:height-one-eq}
  (I_e)_{\mathfrak{q}}=(f_e J_e)_{\mathfrak{q}}\qquad\text{for every prime }\mathfrak{q}\subset C\text{ of height }1.
\end{equation}

Because $f_e J_e$ and $B^e$ are free modules over the normal Noetherian domain~$C$, expressing any element of
\[
  B^e\cap\bigcap_{\htp(\mathfrak{q})=1}(f_e J_e)_{\mathfrak{q}}
\]
in a $C$-basis of $f_e J_e$ over $\operatorname{Frac}(C)$ shows that its coefficients have no poles in height one and therefore lie in $C=\bigcap_{\htp(\mathfrak{q})=1}C_{\mathfrak{q}}$. Hence $f_e J_e$ equals that intersection inside~$B^e$, and~\eqref{eq:height-one-eq} implies $I_e\subseteq f_e J_e$ globally inside $B^e$, proving~(2). Finally, by~\eqref{eq:height-one-eq}, $(D_e)_{\mathfrak{q}}=0$ at every height-one prime $\mathfrak{q}$ of~$C$ (and at $(0)$ by full generic rank), so every prime in $\Supp_C(D_e)$ has height at least~$2$ in $C=A/(\alpha)$, whose preimage in~$A$ has height at least~$3$. This proves~(3).
\end{proof}

\begin{remark}\label{rem:full-dihedral}
Two subtleties in Lemma~\ref{lem:bound} explain the exact hypotheses of Theorem~\ref{thm:main}. First, every nonzero summand $\mathcal{O}_{c,R}$ in~\eqref{eq:plane-split} with $y\le_{D_\Pi}c\le b$ contributes to $(B^e)_{\mathfrak{q}}$, regardless of how large the relative gap $d_{D_\Pi}(x,c)$ is; restricting~\eqref{eq:plane} to rank-two diamonds ($d_D(x,c)=2$) would leave summands with $d_D(x,c)\ge 3$ uncontrolled (and in fact $k_\Pi(e)>0$ occurs only when $d_{D_\Pi}(x,y)\ge 3$). For example, start with a reflection order on the full interval in $I_2(4)$. At one vertex of rank three move the incoming edge from the minimum across the sole outgoing edge. Reverse their comparison while preserving the order of the other edges. The changed incoming edge has relative gap three, so all diamond tests survive. No three-edge path can contain that edge, since the total rank is four. Yet exactly one two-edge path from minimum to maximum changes its decreasing status. Thus even cubic agreement on all subintervals together with the diamond tests is insufficient. Second, the height-one intersection uses freeness of $f_eJ_e$. We need no reflexivity assertion for $I_e$. Already the abstract inclusion $(a,b)\subset\R[a,b]$ is an equality at every height-one prime and misses a residue field globally. Lemma~\ref{lem:depth} controls the codimension of a possible defect by using both free endpoints.
\end{remark}

\section{Proof of Theorem~\ref{thm:main} and intrinsic interval formulation}\label{sec:proof-main}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Notice first that admissibility~\eqref{eq:plane} passes automatically to every subinterval $[x,z]\subseteq[u,b]$, because for any $x\le a<_{D_\Pi}c\le z$ we already have $[a,c]_{D_\Pi}\subseteq[x,z]\subseteq[u,b]$.

We prove claims~(1), (2), and the forward implication of~(3) by induction on the rank $d(u,b)\ge 0$ of an interval $[u,b]$ carrying an admissible order~$\sigma$. For the induction step it suffices to treat the case where on every proper subinterval $[x,z]\subsetneq[u,b]$ we already have $Q_{xz}(T)=\Rt_{xz}(T)$, graded freeness of all terminal outgoing kernels $L_{x,z}(F)$ for $B(z)$, and equality in Lemma~\ref{lem:bound}(2) on $[x,z]$. When $d(u,b)=0$, $u=b$, $Q_{uu}=1=\Rt_{uu}$, $U_u=\varnothing$, and $L_{u,u}(\varnothing)=B(u)^u=A$ is free, so the base case holds.

Assume now that $d(u,b)\ge 1$ and that $\sigma$ is exact on every proper subinterval of $[u,b]$. For every $y\in(u,b]$, the proper upper subinterval $[y,b]\subsetneq[u,b]$ shares the same top element~$b$, the same upward poset $[y,b]\subseteq[1,b]$, and hence the restriction of the same normalized Braden--MacPherson sheaf $B=B(b)$~\cite[Remark~2.5]{OpenAI26}. By the induction hypothesis on $[y,b]$, every terminal outgoing kernel $L_y(G)$ ($G\subseteq U_y$) is graded free over~$A$, and every edge $e'\colon y\to y'$ in $[y,b]$ satisfies $I_{e'}=f_{e'}J_{e'}$ with $D_{e'}=0$. Furthermore, for any bottom outgoing edge $e\colon u\to y$ ($e\in U_u$), the later outgoing set $G_e=\{g\in U_y\mid e<_y g\}$ is a terminal subset of $U_y$ for $<_y$, so $L_y(G_e)$ is graded free over~$A$. Thus Lemma~\ref{lem:bound} applies to every edge $e$ in $[u,b]$, giving $D_e=0$ whenever the lower endpoint of~$e$ is strictly above~$u$, and $I_e\subseteq f_e J_e$ with $\codim_A(\Supp_A(D_e))\ge 3$ (unless $D_e=0$) for every $e\in U_u$.

Fix any real $0<q<1$, set $T=q^{-1/2}-q^{1/2}=(1-q)/\sqrt{q}>0$, and define for $x\in[u,b]$ and $H\subseteq U_x$
\[
  p_x(q)=q^{-d(x,b)/2}P_{x,b}(q),\qquad
  S_x(H)=q^{-d(x,b)/2}h(L_x(H);q).
\]
Notice that replacing $q$ by $q^{-1}$ in $p_x(q)$ gives $p_x(q^{-1})=q^{d(x,b)/2}P_{x,b}(q^{-1})$. By~\eqref{eq:endpoint-ranks}, the full-kernel and empty-condition values at each $x\in[u,b]$ are
\begin{equation}\label{eq:state-endpoints}
  S_x(U_x)=q^{d(x,b)/2}P_{x,b}(q^{-1})=p_x(q^{-1}),\qquad
  S_x(\varnothing)=p_x(q).
\end{equation}
For any edge $e\colon x\to y$ in $[u,b]$ with later sets $F_e\subseteq U_x$ and $G_e\subseteq U_y$ as in~\eqref{eq:later-sets}, the short exact sequences
\begin{gather*}
  0\longrightarrow L_x(F_e\cup\{e\})\longrightarrow L_x(F_e)\longrightarrow I_e\longrightarrow 0,\\
  0\longrightarrow \alpha_e L_y(G_e)\longrightarrow L_y(G_e)\longrightarrow J_e\longrightarrow 0,
\end{gather*}
together with $0\to I_e\to f_e J_e\to D_e\to 0$ and $\deg(f_e)=k(e)=(d(x,y)-1)/2$, yield $h(f_e J_e;q)=q^{k(e)}(1-q)h(L_y(G_e);q)$. Since $d(x,b)-d(x,y)=d(y,b)$, we have
\[
  q^{-d(x,b)/2}q^{k(e)}(1-q)=q^{-d(y,b)/2}q^{-1/2}(1-q)=T\,q^{-d(y,b)/2},
\]
so removing the single edge condition~$e$ changes $S_x$ by
\begin{equation}\label{eq:step-increment}
\begin{aligned}
  S_x(F_e)-S_x(F_e\cup\{e\})&=q^{-d(x,b)/2}h(I_e;q)\\
  &=T\,S_y(G_e)-q^{-d(x,b)/2}h(D_e;q),
\end{aligned}
\end{equation}
where $D_e=0$ whenever $x>u$.

At $x=u$, telescope $S_u(\varnothing)-S_u(U_u)$ by removing the edges of $U_u$ one by one in the local order $<_u$, and then recursively expand each term $S_y(G_e)$ by removing exactly the edges of $U_y\setminus G_e$ in the local order $<_y$, starting from $S_y(U_y)=p_y(q^{-1})$:
\begin{align*}
  S_y(G_e)&=p_y(q^{-1})+\sum_{e'\in U_y\setminus G_e}\bigl(S_y(F_{e'})-S_y(F_{e'}\cup\{e'\})\bigr)\\
  &=p_y(q^{-1})+T\sum_{\substack{(e'\colon y\to y')\in U_y\\e'<_y e}}S_{y'}(G_{e'}).
\end{align*}
Because $U_y\setminus G_e=\{e'\in U_y\mid e'<_y e\}$ consists precisely of the outgoing edges at~$y$ that precede the incoming edge~$e$ in $<_y$, repeated substitution expands along all $\sigma$-decreasing paths starting at~$u$, picking up one factor of~$T$ per edge and terminating in finitely many steps because ambient lengths strictly increase along edges. No global chronology comparing edges at distinct vertices is used. Combining this expansion with~\eqref{eq:state-endpoints} yields
\begin{equation}\label{eq:q-reciprocity}
  p_u(q)=\sum_{u\le z\le b}Q_{uz}(T)\,p_z(q^{-1})-q^{-d(u,b)/2}\sum_{e\in U_u}h(D_e;q).
\end{equation}

On the other hand, ordinary equal-parameter Kazhdan--Lusztig reciprocity~\cite[\S2]{KL79}, \cite[Theorem~5.1.4(iv)]{BB05} gives
\[
  q^{d(u,b)}P_{u,b}(q^{-1})=\sum_{u\le z\le b}R_{uz}(q)P_{z,b}(q).
\]
Evaluating at $q^{-1}$, multiplying by $q^{d(u,b)/2}$, and using $q^{d(u,z)/2}R_{uz}(q^{-1})=\Rt_{uz}(T)$ from~\eqref{eq:rt-def} yields
\begin{equation}\label{eq:kl-reciprocity}
  p_u(q)=\sum_{u\le z\le b}\Rt_{uz}(T)\,p_z(q^{-1}).
\end{equation}
Subtracting~\eqref{eq:kl-reciprocity} from~\eqref{eq:q-reciprocity}, every proper pair $z<b$ cancels by the exactness assumption $Q_{uz}=\Rt_{uz}$ on $[u,z]\subsetneq[u,b]$, while at $z=b$ we have $p_b(q^{-1})=P_{b,b}(q^{-1})=1$. We obtain the exact defect identity
\begin{equation}\label{eq:defect}
  Q_{ub}(T)-\Rt_{ub}(T)=q^{-d(u,b)/2}\sum_{e\in U_u}h(D_e;q).
\end{equation}

Now enumerate $U_u=\{e_1,\dots,e_s\}$ in \emph{reverse} local order $e_1>_u e_2>_u\cdots>_u e_s$, set $H_i=\{e_1,\dots,e_i\}$ ($0\le i\le s$), and put $K_i=L_u(H_i)$. This produces a filtration
\begin{equation}\label{eq:bottom-filtration}
  B^u=K_0\supseteq K_1\supseteq\cdots\supseteq K_s=L_u(U_u)
\end{equation}
whose successive quotients are $K_{i-1}/K_i=I_{e_i}\hookrightarrow f_{e_i}J_{e_i}$ with defects $D_{e_i}=(f_{e_i}J_{e_i})/I_{e_i}$. By~(S1), both endpoints $K_0=B^u$ and $K_s=L_u(U_u)$ are graded free $A$-modules independently of~$\sigma$, and by Lemma~\ref{lem:bound}(1) each target $f_{e_i}J_{e_i}$ is a module of type~$1$ (free over $A/(\alpha_{e_i})$). By Lemma~\ref{lem:depth} with $c=1$, every minimal prime of $\bigcup_{e\in U_u}\Supp_A(D_e)$ has height at most~$3$, whereas by Lemma~\ref{lem:bound}(3) every prime in $\bigcup_{e\in U_u}\Supp_A(D_e)$ has height at least~$3$. Therefore, whenever $\bigoplus_{e\in U_u}D_e\ne 0$, \emph{every minimal prime of the union $\bigcup_{e\in U_u}\Supp_A(D_e)$ has height~$3$}.

Suppose first that $Q_{ub}(T)\ne\Rt_{ub}(T)$, so $[u,b]$ is a minimal failing interval. Then $\bigoplus_{e\in U_u}D_e\ne 0$ by~\eqref{eq:defect}. Lemma~\ref{lem:hilbert-order} with $a=3$ implies that the right-hand side of~\eqref{eq:defect} is strictly positive for all $0<q<1$ and expands at $q=1$ as $e\cdot(1-q)^3+O((1-q)^4)$ for an integer $e\ge 1$. Since $q\mapsto T=(1-q)/\sqrt{q}$ maps $(0,1)$ bijectively onto $(0,\infty)$ with $1-q=T+O(T^2)$ as $q\to 1^-$, it follows that $Q_{ub}(T)>\Rt_{ub}(T)$ for every real $T>0$ and $[T^3](Q_{ub}-\Rt_{ub})=e>0$. Because every reflection $t\in T$ reverses sign in $\det|_V$ and changes $\ell$ by an odd integer, every directed path from $u$ to~$b$ has length congruent to $d(u,b)\pmod 2$, so a nonzero $T^3$ difference forces $d(u,b)$ to be odd. This proves~(2).

Conversely, if $[T^3]Q_{xz}=[T^3]\Rt_{xz}$ on every subinterval of $[u,b]$, then no minimal failing subinterval can exist by~(2), so $\sigma$ is exact on $[u,b]$, proving~(1). Moreover, on $[u,b]$ itself we then have $[T^3](Q_{ub}-\Rt_{ub})=0$, forcing $D_e=0$ and $I_e=f_e J_e$ for every $e\in U_u$. Each quotient $K_{i-1}/K_i=f_{e_i}J_{e_i}$ in~\eqref{eq:bottom-filtration} is now a finitely generated graded free module over $A/(\alpha_{e_i})$, which has the graded free $A$-resolution of length~$1$
\[
  0\longrightarrow F_i(-1)\xrightarrow{\;\cdot\,\alpha_{e_i}\;}F_i\longrightarrow f_{e_i}J_{e_i}\longrightarrow 0
\]
for a graded free $A$-module $F_i$. Assuming inductively on $i\ge 1$ that $K_{i-1}$ is graded free over~$A$ (starting from $K_0=B^u$), applying Schanuel's lemma to the two short exact sequences $0\to K_i\to K_{i-1}\to f_{e_i}J_{e_i}\to 0$ and $0\to F_i(-1)\to F_i\to f_{e_i}J_{e_i}\to 0$ gives $K_i\oplus F_i\simeq K_{i-1}\oplus F_i(-1)$ as graded $A$-modules, so $K_i$ is graded projective. Lifting a homogeneous $\R$-basis of $K_i/A_{>0}K_i$ to homogeneous elements of $K_i$ defines a graded $A$-module map $P\to K_i$ from a graded free $A$-module~$P$ that is surjective by graded Nakayama's lemma, splits by projectivity of~$K_i$, and has zero kernel because $\ker(P\to K_i)/A_{>0}\ker(P\to K_i)=0$. Thus every terminal outgoing kernel $K_i=L_u(H_i)$ is graded free over~$A$, completing the rank induction and the forward direction of~(3).

To finish~(3), suppose conversely that for every subinterval $[x,z]\subseteq[u,b]$, every terminal outgoing kernel $L_{x,z}(F)$ for $B(z)$ is graded free over~$A$, yet $\sigma$ is not exact on $[u,b]$. Choose a minimal failing subinterval $[x_0,z_0]\subseteq[u,b]$ and apply the preceding setup with $(u,b)$ replaced by $(x_0,z_0)$ and $B=B(z_0)$. Then $Q_{x_0 z_0}\ne\Rt_{x_0 z_0}$ while every proper subinterval of $[x_0,z_0]$ is exact, so~\eqref{eq:defect} gives $\bigoplus_{e\in U_{x_0}}D_e\ne 0$ and every minimal prime $\mathfrak{p}$ of $\bigcup_{e\in U_{x_0}}\Supp_A(D_e)$ has height~$3$. Localize~\eqref{eq:bottom-filtration} at such a height-three minimal prime~$\mathfrak{p}$ and pick an index~$i$ with $(D_{e_i})_{\mathfrak{p}}\ne 0$. By hypothesis, both adjacent terminal kernels $K_i$ and $K_{i-1}$ are free over~$A$, so over the three-dimensional regular local ring $R=A_{\mathfrak{p}}$ we have $H^1_{\mathfrak{m}}((K_i)_{\mathfrak{p}})=H^2_{\mathfrak{m}}((K_i)_{\mathfrak{p}})=H^1_{\mathfrak{m}}((K_{i-1})_{\mathfrak{p}})=0$. From $0\to (K_i)_{\mathfrak{p}}\to (K_{i-1})_{\mathfrak{p}}\to (I_{e_i})_{\mathfrak{p}}\to 0$ it follows that $H^1_{\mathfrak{m}}((I_{e_i})_{\mathfrak{p}})=0$, whereas the nonzero finite-length $(D_{e_i})_{\mathfrak p}$ injects into this group because the localized target has depth two, hence vanishing $H^0_{\mathfrak m}$. Hence no failing subinterval exists and $\sigma$ is exact.
\end{proof}

\begin{corollary}\label{cor:lex}
On any Bruhat interval $[u,b]$ of $(W,S)$, associate to each admissible variable incident order~$\sigma$ the vector
\[
  v(\sigma)=\bigl(c_1(\sigma),c_2(\sigma),\dots,c_{d(u,b)}(\sigma)\bigr),\qquad
  c_j(\sigma)=\sum_{\substack{u\le x<z\le b\\d(x,z)=j}}[T^3]Q_{xz}(T).
\]
Then the set of admissible orders is nonempty, and its lexicographic minimizers for $v(\sigma)$ are precisely the exact admissible orders on $[u,b]$.
\end{corollary}

\begin{proof}
Any reflection order on the positive roots of $W_I$ restricts to an admissible and exact order~$ \sigma_0$~\cite[Corollary~3.4]{Dyer93}, \cite[Lemma~3.7]{OpenAI26}. If $\sigma$ is an admissible order that is not exact, let $j\ge 1$ be the least rank difference of a pair $u\le x<z\le b$ with $Q_{xz}\ne\Rt_{xz}$. Every proper subinterval of such a pair $[x,z]$ has smaller rank difference and is therefore exact, so $[x,z]$ is a minimal failing subinterval. Theorem~\ref{thm:main}(2) gives $[T^3]Q_{xz}>[T^3]\Rt_{xz}=[T^3]Q^{\sigma_0}_{xz}$ on every failing pair at rank~$j$ and equality on all exact pairs of rank~$\le j$, whence $c_i(\sigma)=c_i(\sigma_0)$ for $i<j$ and $c_j(\sigma)>c_j(\sigma_0)$.
\end{proof}

Corollary~\ref{cor:lex} can be stated entirely in terms of the unlabelled poset $([u,b],\le)$, without reference to $(W,S)$ or the ambient realization~$V$:

\begin{proposition}\label{prop:intrinsic-poset}
Both the directed Bruhat edges on $[u,b]$ and the collection of all full relative dihedral subgraphs $([x,c]_D,\le_D)$ of relative rank $d_D(x,c)\ge 2$ inside $[u,b]$ are uniquely determined by the abstract poset $([u,b],\le)$. Consequently, admissibility~\eqref{eq:plane} and the lexicographic criterion of Corollary~\ref{cor:lex} depend only on $([u,b],\le)$.
\end{proposition}

\begin{proof}
By~\cite[Theorem~3.4]{OpenAI26} for arbitrary Coxeter systems (see~\cite[Proposition~3.3]{Dyer91} for finite systems), the directed Bruhat graph of $[u,b]$ is reconstructed from the Hasse cover relation of $([u,b],\le)$ as the smallest set of comparable directed pairs containing all covers and closed under adding the long diagonal $a_0\to a_3$ of any six-vertex layered subgraph $\{a_0\}\cup\{b_1,c_1\}\cup\{b_2,c_2\}\cup\{a_3\}$ whose eight consecutive arrows are already present. Next, as in~\cite[Lemma~3.2 and Proposition~3.5]{OpenAI26}, consider any subset $M\subseteq[u,b]$ partitioned into layers $L_0,L_1,\dots,L_m$ ($m\ge 2$) of sizes $1,2,\dots,2,1$ such that: (i)~every pair of vertices in consecutive layers $L_{r-1},L_r$ is joined by a directed Bruhat edge; and (ii)~every pair $(p,q)\in L_{r-1}\times L_{r+1}$ two layers apart has \emph{exactly two} directed two-edge paths $p\to w\to q$ in the ambient Bruhat graph of $[u,b]$ (namely the two vertices of~$L_r$). Any full relative dihedral interval $[x,c]_D$ of relative gap $m=d_D(x,c)\ge 2$ satisfies~(i) and~(ii) because two-edge ambient paths with distinct reflection labels share the unique root plane $\Pi=\im(qp^{-1}-1)$ of their product~\cite[Lemma~3.1]{OpenAI26} and a relative gap~$2$ interval in~$D$ has two intermediate vertices. Conversely, given any layered subset~$M$ satisfying~(i) and~(ii), the two edges from $L_0=\{x\}$ to $L_1$ have distinct root labels spanning a root plane~$\Pi$ with dihedral group $D=D_\Pi$; because every pair $(p,q)\in L_{r-1}\times L_{r+1}$ has two two-edge paths through $L_r$, the common-plane property propagates inductively across all layers $L_0,\dots,L_m$, placing $M$ in~$Dx$ with $p<_D q$. Inside~$D$, an even relative gap $2t\ge 2$ has $t$ intermediate layers of odd relative distance $1,3,\dots,2t-1$ from the bottom, each of size~$2$ and at odd relative distance from the top as well, producing $2t$ relative two-edge paths. Condition~(ii) says there are only~$2$ ambient two-edge paths between $p\in L_{r-1}$ and $q\in L_{r+1}$, forcing $2t=2$, so $d_D(p,q)=2$, every consecutive edge between $L_{r-1}$ and $L_r$ has relative gap~$1$, and $M$ has two vertices at every internal relative rank $1,\dots,m-1$ below $L_m=\{c\}$, exhausting $[x,c]_D$. The relative edges of $[x,c]_D$ are then precisely the directed Bruhat edges joining vertices of~$M$ across layers of odd index difference $s-r>0$, with $k_\Pi(e)=(s-r-1)/2$.
\end{proof}

\section{The eight-cycle test in finite simply laced Coxeter systems}\label{sec:finite}

We now prove Theorem~\ref{thm:cycle}, beginning with an elementary scalar recursion showing that admissibility alone forces exactness on every dihedral interval.

\begin{lemma}\label{lem:dihedral-scalar}
Let $\Pi$ be a root plane with dihedral subgroup $D=D_\Pi$, and let $[x,c]_D\subseteq[u,b]$ be a full relative dihedral interval carrying an admissible variable incident order~$\sigma$. Then the decreasing-path polynomial $Q^D_{xz}(T)$ computed inside $[x,c]_D$ coincides with the dihedral normalized $R$-polynomial $\Rt^D_{xz}(T)$ for every $x\le_D z\le_D c$.
\end{lemma}

\begin{proof}
Induct on $d_D(x,c)\ge 0$, the case $x=c$ being trivial. On $[x,c]_D$, every vertex $v\le_D c$ has exactly $d_D(v,c)$ outgoing relative edges inside $[x,c]_D$ (two to each higher layer at odd relative distance strictly below~$c$, plus one to~$c$ itself if $d_D(v,c)$ is odd). For any $v\in[x,c]_D$ and any subset $H$ of outgoing relative edges at~$v$ in $[x,c]_D$, set $s_v(H)=q^{-d_D(v,c)/2}q^{|H|}$, so $s_v(\text{all})=q^{d_D(v,c)/2}$ and $s_v(\varnothing)=q^{-d_D(v,c)/2}$. For a relative edge $e\colon x\to y$ in $[x,c]_D$ with later relative sets $F^D_e$ (of size $h_x=h_x(e;x,c,D)$) and $G^D_e$ (of size $h_y=h_y(e;x,c,D)$), admissibility~\eqref{eq:plane} gives $h_x=h_y+(d_D(x,y)-1)/2$, whence
\begin{align*}
  s_x(F^D_e)-s_x(F^D_e\cup\{e\})&=q^{-d_D(x,c)/2}q^{h_x}(1-q)\\
  &=(q^{-1/2}-q^{1/2})\,q^{-d_D(y,c)/2}q^{h_y}=T\,s_y(G^D_e).
\end{align*}
Expanding from $x$ along $\sigma$-decreasing relative paths in $[x,c]_D$ yields
\[
  q^{-d_D(x,c)/2}=\sum_{x\le_D z\le_D c}Q^D_{xz}(T)\,q^{d_D(z,c)/2},
\]
an identity independent of~$\sigma$. Subtracting the same identity for a reflection order on~$D$ (for which $Q^D=\Rt^D$ by~\cite[Corollary~3.4]{Dyer93}) and canceling proper pairs $z<_D c$ by induction yields $Q^D_{xc}(T)=\Rt^D_{xc}(T)$.
\end{proof}

\begin{table}[htbp]
\caption{The two gap-five ten-cycle representatives in $A_3=S_4$ up to diagram symmetry $w\mapsto w_0 w w_0$. Labels are left value transpositions; second vertices $b_i$ lie between consecutive first-edge labels $e_i,e_{i+1}$.}\label{tab:gap-five}
\centering
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}p{0.75in}p{1.05in}p{1.62in}p{1.15in}@{}}
\toprule
$(x,z)$ & Cyclic labels & Second vertices $(b_1,\dots,b_5)$ & $A_2$ betweenness \\
\midrule
$(1234,3421)$ & $(34,23,12,24,13)$ & $(1423,3124,2431,3412,3241)$ & $24$ between $34,23$; $13$ between $23,12$ \\
$(2134,4321)$ & $(23,34,13,24,14)$ & $(4123,2341,4312,4231,3421)$ & $24$ between $23,34$; $14$ between $34,13$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:cycle}]
Assume that the finite-rank parabolic subgroup $W_I$ supporting~$b$ is finite and simply laced, so its root system $\Phi\subset V$ carries a $W_I$-invariant positive definite inner product $\langle-,-\rangle$ in which every root $\alpha\in\Phi$ has $\langle\alpha,\alpha\rangle=2$ and reflection $t_\alpha(v)=v-\langle\alpha,v\rangle\alpha$. By Theorem~\ref{thm:main}(1), it suffices to evaluate $[T^3](Q_{xz}-\Rt_{xz})$ for an arbitrary comparable pair $u\le x<z\le b$.

Consider any directed three-edge path $x=x_0\xrightarrow{e_1}x_1\xrightarrow{e_2}x_2\xrightarrow{e_3}x_3=z$ in $[u,b]$, with reflection product $g=zx^{-1}=t_{\alpha_3}t_{\alpha_2}t_{\alpha_1}$. Expanding $g-1$ on any $v\in V$ gives
\[
  (t_{\alpha_3}t_{\alpha_2}t_{\alpha_1}-1)(v)=-\langle\alpha_1,v\rangle\,t_{\alpha_3}t_{\alpha_2}(\alpha_1)-\langle\alpha_2,v\rangle\,t_{\alpha_3}(\alpha_2)-\langle\alpha_3,v\rangle\,\alpha_3.
\]
The vectors $w_1=t_{\alpha_3}t_{\alpha_2}(\alpha_1)$, $w_2=t_{\alpha_3}(\alpha_2)$, and $w_3=\alpha_3$ are related to $\alpha_1,\alpha_2,\alpha_3$ by an upper-triangular matrix with diagonal entries~$1$; consequently, when $\alpha_1,\alpha_2,\alpha_3$ are linearly independent, both $\{\alpha_1,\alpha_2,\alpha_3\}$ and $\{w_1,w_2,w_3\}$ span the three-dimensional subspace $\im(zx^{-1}-1)=\operatorname{span}(\alpha_1,\alpha_2,\alpha_3)$. When $\alpha_1,\alpha_2,\alpha_3$ are linearly dependent, since consecutive edge labels $\alpha_1\ne\alpha_2$ are nonproportional, $\Pi=\operatorname{span}(\alpha_1,\alpha_2,\alpha_3)$ is a two-dimensional root plane, $g=t_{\alpha_3}t_{\alpha_2}t_{\alpha_1}$ is an odd-length product of reflections in $D_\Pi$ and hence a reflection $t_\gamma$ ($\gamma\in\Phi\cap\Pi$), and $x\to z$ is a direct edge with label $\alpha_{xz}=\gamma\in\Pi$.

\emph{Case 1: $x\to z$ is a direct reflection edge.}
Then $\dim\im(zx^{-1}-1)=1$, so no three-edge path from $x$ to~$z$ can have linearly independent labels. Every three-edge path $x\to x_1\to x_2\to z$ therefore has labels spanning a unique root plane $\Pi\supset\R\alpha_{xz}$, meaning the entire path lies in the full relative dihedral interval $[x,z]_{D_\Pi}$. Distinct planes $\Pi,\Pi'\ni\alpha_{xz}$ intersect in $\R\alpha_{xz}$, and a three-edge path cannot repeat the single root $\alpha_{xz}$ on all three steps because $t_\alpha^2=1$ forbids consecutive edges with label~$\alpha$. Thus the three-edge paths from $x$ to~$z$ partition disjointly over the root planes $\Pi\ni\alpha_{xz}$ with $d_{D_\Pi}(x,z)\ge 3$. On each such $[x,z]_{D_\Pi}$, Lemma~\ref{lem:dihedral-scalar} shows that $\sigma$ has the exact same number $[T^3]Q^{D_\Pi}_{xz}=[T^3]\Rt^{D_\Pi}_{xz}$ of decreasing three-edge paths as a genuine reflection order on $W_I$. Summing over $\Pi\ni\alpha_{xz}$ gives $[T^3]Q_{xz}=[T^3]\Rt_{xz}$.

\emph{Case 2: $x\not\to z$.}
If there are no three-edge paths from $x$ to~$z$, then $[T^3]Q_{xz}=0=[T^3]\Rt_{xz}$ (as any reflection order satisfies $Q=\Rt$). Suppose at least one three-edge path from $x$ to~$z$ exists. Since $x\not\to z$, no three-edge path has coplanar labels, so \emph{every} three-edge path from $x$ to~$z$ has linearly independent labels spanning the same three-dimensional subspace $W_0=\im(zx^{-1}-1)\subset V$. Let $\Phi_0=\Phi\cap W_0$ be the root subsystem cut out by $W_0$, and let $W'=W(\Phi_0)\le W_I$ be the reflection subgroup generated by $\{t_\alpha\mid\alpha\in\Phi_0\}$. Because $\Phi$ is finite and simply laced of rank~$\ge 3$ on $W_0=\operatorname{span}(\Phi_0)$, $\Phi_0$ is a finite simply laced root system of rank~$3$, hence isomorphic to $A_1^3$, $A_2\times A_1$, or $A_3$ (any set of three simple roots has pairwise inner products in $\{0,-1\}$, and a $3$-cycle of $-1$ inner products would have singular Gram matrix on $(\alpha_1+\alpha_2+\alpha_3)$).

Let $x_0\in W'x$ be the unique element of minimum ambient length in the coset $W'x$~\cite[Theorem~1.4]{Dyer91} (compare~\cite[Theorem~2.2]{EMS26} after inversion). For every positive root $\beta\in\Phi_0^+$ of $W'$ (meaning $\beta\in\Phi_0\cap\Phi^+$), minimality of $\ell(x_0)$ forces $\ell(t_\beta x_0)>\ell(x_0)$, i.e., $x_0^{-1}(\beta)\in\Phi^+$; hence $w\mapsto wx_0$ is a Bruhat-graph and Bruhat-order isomorphism from $(W',\le_{W'})$ onto $(W'x,\le_{W'})$ preserving all directed reflection edges, and $a\le_{W'}c$ implies $a\le c$. Crucially, because $\Phi_0=\Phi\cap W_0$ is the full intersection of $\Phi$ with $W_0$, every root plane $\Pi\subset W_0$ satisfies $\Phi\cap\Pi=\Phi_0\cap\Pi$, so the dihedral reflection subgroup of $W'$ attached to $\Pi$ equals the full ambient dihedral subgroup $D_\Pi\le W_I$. Consequently $\sigma$ remains admissible on $[x,z]_{W'}\subseteq[u,b]$, any ambient reflection order restricts to a reflection order on $\Phi_0^+$, and every ambient three-edge path from $x$ to~$z$ lies inside $[x,z]_{W'}$.

Consider now the intermediate bipartite graph $\Gamma_{xz}$ of three-edge paths from $x$ to~$z$, which coincides with the corresponding graph inside $(W',\le_{W'})$. In a finite simply laced system, every root plane $\Pi\subset W_0$ has type $A_1^2$ or $A_2$ (maximum relative rank~$2$ or~$3$), so its only positive even relative rank difference is~$2$. Hence for any directed two-edge path $p\to w\to q$ in $[x,z]_{W'}$, the plane $\Pi$ of its two labels has $d_{D_\Pi}(p,q)=2$, giving \emph{exactly two} two-edge paths between $p$ and~$q$ (namely the diamond $[p,q]_{D_\Pi}$). Applying this to $p=x$, $q=y_2$ and to $p=y_1$, $q=z$ shows that every vertex in either part of $\Gamma_{xz}$ has degree~$2$ in $\Gamma_{xz}$, so $\Gamma_{xz}$ is a disjoint union of even cycles of length $2m\ge 4$. Moreover, $m=2$ (a four-cycle with first vertices $y_1,y'_1$ and second vertices $y_2,y'_2$) cannot occur: the two diamonds $x\to\{y_1,y'_1\}\to y_2$ and $x\to\{y_1,y'_1\}\to y'_2$ would both lie in the single plane $\Pi=\operatorname{span}(\alpha_{x,y_1},\alpha_{x,y'_1})$, forcing the third edges from $\{y_2,y'_2\}$ to~$z$ (via the diamond $y_1\to\{y_2,y'_2\}\to z$) into~$\Pi$ as well and contradicting linear independence. Thus every component of $\Gamma_{xz}$ is a $2m$-cycle with $m\ge 3$.

We claim that on any $2m$-cycle component $C=(a_1,b_1,a_2,b_2,\dots,a_m,b_m)$ of $\Gamma_{xz}$ (where $e_i\colon x\to a_i$ are the first edges, $b_i$ lies on the diamond $[x,b_i]_{D_i}$ between $a_i$ and $a_{i+1}$ with indices modulo~$m$, and $a_i\xrightarrow{g_{i,i-1}}b_{i-1}$, $a_i\xrightarrow{g_{i,i}}b_i$ are the two middle edges out of~$a_i$), the number of $\sigma$-decreasing three-edge paths in~$C$ equals the number of cyclic local maxima among $(e_1,\dots,e_m)$ under $<_x$ (indices~$i$ with $e_{i-1}<_x e_i$ and $e_{i+1}<_x e_i$). Indeed, on any rank-two diamond $p\xrightarrow{f_1}r_1\xrightarrow{f'_1}q$, $p\xrightarrow{f_2}r_2\xrightarrow{f'_2}q$ with $f_1<_p f_2$, admissibility~\eqref{eq:plane} for the two gap-one edges in the gap-two interval ($k_\Pi=0$) gives $h_p(f_1)=1\implies h_{r_1}(f_1)=1\implies f_1<_{r_1}f'_1$ (nondropping) and $h_p(f_2)=0\implies h_{r_2}(f_2)=0\implies f'_2<_{r_2}f_2$ (dropping). Applying this diamond rule first at $p=x$, $q=b_i$ and then at $p=a_i$, $q=z$:
\begin{itemize}
\item If $a_i$ is a cyclic local minimum ($e_i<_x e_{i-1}$ and $e_i<_x e_{i+1}$), neither $g_{i,i-1}$ nor $g_{i,i}$ precedes $e_i$ at $a_i$, giving $0$ decreasing paths through~$a_i$.
\item If $a_i$ is a cyclic local maximum ($e_{i-1}<_x e_i$ and $e_{i+1}<_x e_i$), both $g_{i,i-1}<_{a_i}e_i$ and $g_{i,i}<_{a_i}e_i$ drop at~$a_i$; on the upper diamond $a_i\to\{b_{i-1},b_i\}\to z$, exactly the $<_{a_i}$-larger of $\{g_{i,i-1},g_{i,i}\}$ drops again at its second vertex, giving exactly $1$ decreasing path through~$a_i$.
\item If $a_i$ has one drop and one nondrop at the first step---say $e_{i-1}<_x e_i<_x e_{i+1}$---then $g_{i,i-1}<_{a_i}e_i<_{a_i}g_{i,i}$ by transitivity of $<_{a_i}$. Thus only $g_{i,i-1}$ drops at~$a_i$, whereas on the upper diamond $a_i\to\{b_{i-1},b_i\}\to z$ we have $g_{i,i-1}<_{a_i}g_{i,i}$, so only the branch through $g_{i,i}$ drops at~$b_i$ while $g_{i,i-1}$ fails to drop at $b_{i-1}$. Hence $0$ paths through~$a_i$ decrease at both steps.
\end{itemize}
Summing over $i=1,\dots,m$ proves the cyclic-maxima count (compare~\cite[Theorem~7.3]{EM25} and~\cite[Proposition~3.16]{EMP26} for genuine reflection orders).

Finally, in $W'\in\{A_1^3,A_2\times A_1,A_3\}$ the longest element has length $L\in\{3,4,6\}$, and an odd relative gap $d_{W'}(x,z)\ge 3$ must be $3$ or~$5$.
\begin{itemize}
\item \emph{Relative gap $d_{W'}(x,z)=3$.} Write $i=\ell_{W'}(xx_0^{-1})$, so $\ell_{W'}(zx_0^{-1})=i+3\le L\le 6$. Because $W'$ has $|\Phi_0^+|=L$ reflections, a vertex of length~$r$ in $W'$ has $r$ incoming and $L-r$ outgoing reflections in $W'$~\cite[Corollary~1.4.5]{BB05}. Hence the number of first vertices in $\Gamma_{xz}$ is at most $L-i$ and the equal number of second vertices is at most $i+3$; since $\min(L-i,i+3)\le\lfloor(L+3)/2\rfloor\le 4$, $\Gamma_{xz}$ has at most~$4$ first vertices. Because every cycle has $m\ge 3$ first vertices, $\Gamma_{xz}$ is a single six-cycle ($m=3$) or eight-cycle ($m=4$). Moreover, at relative gap~$3$ every relative path of length~$3$ is saturated, so the normalized $R$-polynomial $\Rt^{W'}_{xz}(T)$ of degree~$3$ is monic ($[T^3]\Rt_{xz}=[T^3]\Rt^{W'}_{xz}=1$) by the simple-descent recurrence. On a six-cycle ($m=3$), any total order on $3$ elements has a unique cyclic maximum. On an eight-cycle ($m=4$), a total order on $4$ elements on a $4$-cycle has $1$ cyclic maximum if and only if its two largest elements are consecutive, and $2$ cyclic maxima if and only if its two largest elements are opposite, yielding excess $+1$.
\item \emph{Relative gap $d_{W'}(x,z)=5$.} This occurs only when $W'\cong A_3\cong S_4$ ($L=6$) and $\{\ell_{W'}(xx_0^{-1}),\ell_{W'}(zx_0^{-1})\}\in\{\{0,5\},\{1,6\}\}$. Identifying $W'$ with $S_4$ in one-line notation, either $x=1234$ and $z$ is one of the three coatoms $\{4231,3421,4312\}$ of $4321$, or $z=4321$ and $x$ is one of the three atoms $\{2134,1324,1243\}$. Among these six pairs, $1234\to 4231$ and $1324\to 4321$ (both with value transposition $14$) are direct reflection edges, leaving four non-edge pairs: $(1234,3421)$ and its reverse-conjugate $(1234,4312)$ at bottom $1234$, and $(2134,4321)$ and its reverse-conjugate $(1243,4321)$ at top $4321$ (conjugation by the diagram automorphism $w_0=4321$, reversing both positions and values, exchanges $(1234,3421)\leftrightarrow(1234,4312)$ and $(2134,4321)\leftrightarrow(1243,4321)$; compare~\cite[Theorem~7.3 and Remark~7.5]{EM25}). Table~\ref{tab:gap-five} records the two representatives $(1234,3421)$ and $(2134,4321)$: in each case $\Gamma_{xz}$ is a single ten-cycle ($m=5$) using five of the six transposition labels, and $[x,z]_{S_4}$ contains two full relative $A_2$ intervals $[x,c]_{A_2}$ of relative gap~$3$ (permuting three values from increasing to decreasing order). Applying~\eqref{eq:plane} to the long arrow $e_{\mathrm{long}}$ ($d_{A_2}=3$, $k_\Pi=1$) of such an $[x,c]_{A_2}$ gives $h_x(e_{\mathrm{long}})-0=1$, forcing $e_{\mathrm{long}}$ to lie strictly between the two relative-$A_2$ atom edges in $<_x$. Writing the five cyclic first-edge labels around the $5$-cycle $A-B-C-D-E-A$ in either row of Table~\ref{tab:gap-five} as $(A,B,C,D,E)$, the two betweenness constraints place $D$ strictly between $A$ and~$B$ and $E$ strictly between $B$ and~$C$ in $<_x$. Checking four cases according to the position of $B$ relative to $A,C$ shows that $(A,B,C,D,E)$ always has at least two cyclic maxima:
\begin{itemize}
\item if $A<_x B<_x C$, betweenness forces $A<_x D<_x B<_x E<_x C$, so $C$ beats its cyclic neighbors $\{B,D\}$ and $E$ beats its cyclic neighbors $\{D,A\}$;
\item symmetrically, if $C<_x B<_x A$, betweenness forces $C<_x E<_x B<_x D<_x A$, so $A$ beats $\{E,B\}$ and $D$ beats $\{C,E\}$;
\item if $B$ exceeds both $A$ and~$C$, then $A<_x D<_x B$ and $C<_x E<_x B$, so $B$ beats $\{A,C\}$, while $D$ beats $\{C,E\}$ when $E<_x D$ and $E$ beats $\{D,A\}$ when $D<_x E$;
\item if $B$ is smaller than both $A$ and~$C$, reversing $<_x$ preserves betweenness and puts $B$ above $\{A,C\}$, yielding two cyclic minima for $<_x$ and hence two cyclic maxima because peaks and troughs alternate on any cycle.
\end{itemize}
Since no $5$-cycle can have three nonadjacent vertices, the number of cyclic maxima is at most~$2$, hence \emph{identically~$2$} for every admissible order---matching any reference reflection order ($[T^3]\Rt_{xz}=2$).
\end{itemize}
Theorem~\ref{thm:main}(1) now completes the proof.
\end{proof}

\begin{corollary}\label{cor:sn-four}
Let $\sigma$ be an admissible variable incident order on a Bruhat interval $[u,b]$ in the symmetric group $S_n$ ($n\ge 1$), and fix any reference reflection order~$\prec$ on $S_n$. For each four-element subset $J\subset\{1,\dots,n\}$ (vacuous when $n<4$), let $Q^{(J)}_{xz}(T)$ and $Q^{(J),\prec}_{xz}(T)$ count $\sigma$-decreasing and $\prec$-decreasing paths from $x$ to~$z$ inside $[u,b]$ that use only transpositions permuting two values in~$J$. Then $\sigma$ is exact on $[u,b]$ if and only if $Q^{(J)}_{xz}(T)=Q^{(J),\prec}_{xz}(T)$ (or merely $[T^3]Q^{(J)}_{xz}=[T^3]Q^{(J),\prec}_{xz}$) for every four-element subset $J\subset\{1,\dots,n\}$ and every $u\le x<z\le b$.
\end{corollary}

\begin{proof}
For fixed $J$, let $W_J$ permute the four values of $J$ and let $V_J$ be the span of the corresponding roots. Its roots are exactly $\Phi\cap V_J$, so every internal root plane is full. If $x,z$ are in different cosets or are incomparable in the relative order, both restricted counts are zero. Otherwise they count paths in the relative interval $[x,z]_{W_J}$, where admissibility is inherited. Suppose first that $\sigma$ is exact in the ambient interval. A forbidden eight-cycle in any such relative interval, possibly on a smaller pair $p,q$, would also be forbidden in the ambient interval. Indeed $qp^{-1}$ would have a three-dimensional moved space, necessarily $V_J$. This rules out an ambient reflection edge, and every ambient triple for $p,q$ has all labels in $V_J$ by the span argument. Thus the same eight-cycle and bottom comparisons occur in both graphs. Theorem~\ref{thm:cycle} now gives exactness in the relative interval, where the restriction of $\prec$ is a reflection order. Conversely, failure of ambient exactness gives a forbidden cycle. In the subsystem $W'$ of the proof above it has relative gap three and four first vertices. Since $\lfloor(L+3)/2\rfloor\le 3$ for $L\le4$, only type $A_3$ can occur. In type $A$, transpositions on each connected component of their support graph generate the full symmetric group on that component, of rank one less than its size. Irreducible rank three therefore gives one nontrivial component on four values $J$. All triples for this pair survive restriction to $J$, so the restricted cubic coefficients differ by one. When $n<4$ such a failure is impossible.
\end{proof}

\section{Why ambient rank-three tests fail: a minimal failure at rank five}\label{sec:example}

Theorem~\ref{thm:main} reduces all-degree exactness to cubic coefficients $[T^3]Q_{xz}=[T^3]\Rt_{xz}$, and Corollary~\ref{cor:sn-four} further restricts type-$A$ testing to relative $A_3$ subgroups on four values. One might ask whether it suffices to test $[T^3]Q_{xz}=[T^3]\Rt_{xz}$ (or full equality $Q_{xz}=\Rt_{xz}$) only on subintervals $[x,z]\subseteq[u,b]$ of \emph{ambient} rank difference $d(x,z)=\ell(z)-\ell(x)=3$. That ambient rank-three test fails.

Each directed reflection edge increases ambient length by a positive odd number. In a relative $A_3$ interval of gap three, every edge of a three-edge path is a relative cover. In $S_n$, swapping values $a<a'$ in increasing positional order increases the inversion count by $1+2r$, where $r$ counts the intervening positions whose values are strictly between $a$ and $a'$. The swapped pair adds one inversion, and each such intermediate value adds two more. For a relative cover on $J$, all $r$ values are outside $J$. In the example below one of the three steps has $r=1$, giving ambient rank five. A proper subinterval misses at least one endpoint and cannot test this pair.

\begin{table}[htbp]
\caption{Admissible total order on the $84$ directed Bruhat edges of $[12435,42513]$ in $S_5$, listed earliest first by $1$-based lexicographic index on $(\text{source},\text{target})$.}\label{tab:s5-order}
\centering
\small\ttfamily
\begin{tabular}{*{14}{r}}
\toprule
84&78&70&62&73&74&79&76&80&65&66&71&68&69\\
72&57&58&60&52&55&47&30&38&39&48&49&40&41\\
42&67&53&44&50&51&45&27&33&19&23&8&9&2\\
12&16&18&17&36&64&37&13&15&14&24&25&56&3\\
4&7&81&82&75&43&83&77&46&11&1&6&5&10\\
26&28&29&59&31&32&61&20&34&63&35&21&22&54\\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}\label{prop:s5-witness}
In $S_5$ (written in one-line notation), let $u=12435$ ($\ell(u)=1$) and $b=42513$ ($\ell(b)=6$), so $[u,b]$ has ambient rank $d(u,b)=5$, $32$ vertices, $84$ directed reflection edges, and $239$ comparable pairs $u\le x\le z\le b$. Index the $84$ directed edges from $1$ to~$84$ lexicographically by source and target, and equip $[u,b]$ with the global total edge order $\sigma$ printed earliest-first in Table~\ref{tab:s5-order}. Then:
\begin{enumerate}
\item $[u,b]$ contains $88$ full relative dihedral intervals $[x,c]_D$ of relative gap $d_D(x,c)\ge 2$ ($83$ of gap~$2$ and $5$ of gap~$3$), yielding $166+15=181$ nontrivial equations~\eqref{eq:plane}, every one of which holds for~$\sigma$;
\item for all $238$ proper comparable pairs $[x,z]\subsetneq[u,b]$---including all $39$ subintervals of ambient rank $d(x,z)=3$---one has $Q_{xz}(T)=\Rt_{xz}(T)$; and
\item on the full interval $[u,b]$,
\begin{equation}\label{eq:s5-discrepancy}
  Q_{12435,42513}(T)=T^5+2T^3\ne T^5+T^3=\Rt_{12435,42513}(T),
\end{equation}
with $\sigma$-decreasing three-edge paths through the intermediate pairs $(12453,42153)$ and $(32415,42315)$, both inside the $10$-vertex relative interval $[u,b]_{W_J}$ in the $A_3$ coset on $J=\{1,3,4,5\}$ fixing value~$2$ in position~$2$.
\end{enumerate}
\end{proposition}

\begin{proof}
In $S_5$, $x\le z$ in strong Bruhat order if and only if for every $1\le r\le 4$ the sorted prefix of length~$r$ of~$x$ is componentwise at most that of~$z$~\cite[Theorem~2.1.5]{BB05}, and $x\to y$ is a directed reflection edge if and only if $x<y$ and $x,y$ differ in two positions (transposing those two values on the left). Direct enumeration (Section~\ref{sec:checks}) gives the $32$ vertices, $84$ edges, $88$ relative dihedral intervals of gap~$\ge 2$ ($83$ diamonds with $2$ outgoing bottom edges apiece and $5$ relative-$A_2$ hexagons with $3$ outgoing bottom edges apiece, totaling $83\cdot 2+5\cdot 3=181$ checks of~\eqref{eq:plane}), and agreement $Q_{xz}=\Rt_{xz}$ on all $238$ proper pairs against the left simple-descent recurrence (diagonal one and value zero unless $x\le z$), obtained from~\cite[Theorem~5.1.1]{BB05} by inversion and~\eqref{eq:rt-def}
\begin{equation}\label{eq:left-descent}
  \Rt_{xz}(T)=\Rt_{sx,sz}(T)+\mathbf{1}_{\{\ell(sx)>\ell(x)\}}\,T\,\Rt_{x,sz}(T)\qquad (\ell(sz)<\ell(z),\;s\in S).
\end{equation}

The coset $W_Ju$ has $24$ elements, all fixing value $2$ in position $2$. Deleting that position and relabelling $1,3,4,5$ as $1,2,3,4$ in increasing order identifies the relative graph with that of $S_4$. The relative interval $[u,b]_{W_J}$ then corresponds to the ten vertices of $[1324,3412]$ in $S_4$, of relative rank three with no direct edge between its endpoints. Table~\ref{tab:s5-cycle} lists all eight three-edge paths between $12435$ and $42513$. Around the eight-cycle $\Gamma_{ub}$, the four first vertices in cyclic order are $(12453,12534,32415,42135)$, whose edges out of $12435$ occupy $1$-based positions $(67,42,68,58)$ in Table~\ref{tab:s5-order}. The two largest positions $68$ and $67$ sit at opposite vertices $32415$ and $12453$ of the four-cycle, violating Theorem~\ref{thm:cycle} and producing the two decreasing triples $(67>66>63)$ and $(68>12>1)$ in Table~\ref{tab:s5-cycle}.
\end{proof}

\begin{table}[htbp]
\caption{All eight three-edge paths on $[12435,42513]$ in $S_5$, ordered cyclically around $\Gamma_{12435,42513}$. Positions $(p_1,p_2,p_3)$ are $1$-based positions ($1=\text{earliest}$, $84=\text{latest}$) in Table~\ref{tab:s5-order}.}\label{tab:s5-cycle}
\centering
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}llllll@{}}
\toprule
$(y_1,y_2)$ & Gaps & Labels & Lex & Positions & Decreasing? \\
\midrule
$(12453,12543)$ & $(1,1,3)$ & $(35,45,14)$ & $(1,8,18)$ & $(67,40,45)$ & No ($40<45$) \\
$(12534,12543)$ & $(1,1,3)$ & $(45,34,14)$ & $(2,12,18)$ & $(42,43,45)$ & No ($42<43<45$) \\
$(12534,32514)$ & $(1,3,1)$ & $(45,13,34)$ & $(2,15,72)$ & $(42,51,15)$ & No ($42<51$) \\
$(32415,32514)$ & $(3,1,1)$ & $(13,45,34)$ & $(6,70,72)$ & $(68,3,15)$ & No ($3<15$) \\
$(32415,42315)$ & $(3,1,1)$ & $(13,34,35)$ & $(6,71,84)$ & $(68,12,1)$ & Yes ($68>12>1$) \\
$(42135,42315)$ & $(3,1,1)$ & $(14,13,35)$ & $(7,82,84)$ & $(58,60,1)$ & No ($58<60$) \\
$(42135,42153)$ & $(3,1,1)$ & $(14,35,15)$ & $(7,81,83)$ & $(58,59,63)$ & No ($58<59<63$) \\
$(12453,42153)$ & $(1,3,1)$ & $(35,14,15)$ & $(1,11,83)$ & $(67,66,63)$ & Yes ($67>66>63$) \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}\label{rem:not-framed}
The admissible order of Table~\ref{tab:s5-order} is \emph{not} a dihedral-framed local reflection order in the sense of Gao, Gui, Zeng, and Zhang~\cite[Definitions~4.2--4.3]{GGZZ26}. On the commuting $A_1\times A_1$ diamond with bottom $12435$, branches $42135$ (label~$14$) and $12453$ (label~$35$), and top $42153$, the two bottom edges have $1$-based positions $58<67$ (lex indices $7$ and~$1$) and the two upper edges have positions $59<66$ (lex indices $81$ and~$11$). At the two middle vertices we have $58<59$ and $67>66$, so~\eqref{eq:plane} holds on the diamond; however, any dihedral framing on a diamond with bottom order $e_1<_{\mathrm{bot}}e_2$ reverses the branch order of the two incoming edges at the top ($f_2<_{\mathrm{top}}f_1$), because in $I_2(2)=\langle s,t\mid s^2=t^2=(st)^2=1\rangle$ the framing order at $st$ compares neighbors $(t,s)$ in the same generator order $(s\cdot 1,t\cdot 1)$ at~$1$, swapping the $s$-first and $t$-first branches. Keeping admissibility~\eqref{eq:plane} separate from dihedral framing is therefore essential.
\end{remark}

\section{Variance minimization for framed local reflection orders}\label{sec:chow}

We conclude by applying the type-$0$ case ($c=0$) of Lemma~\ref{lem:depth} to the local reflection orders and equivariant Coxeter Chow rings of Gao, Gui, Zeng, and Zhang~\cite{GGZZ26}. Every statement in Theorem~\ref{thm:variance} is conditional on the cited results of~\cite{GGZZ26}, retaining their full dihedral framing hypothesis.

Fix a nonsingleton Bruhat interval $[u,b]$ of rank $d=d(u,b)\ge 1$ in $(W,S)$, and let $\mathcal{P}_{u,b}$ be the finite nonempty set of all directed paths $\pi=(u=x_0\to x_1\to\cdots\to x_m=b)$ ($m\ge 1$) in the Bruhat graph of $[u,b]$. Recall from~\cite[Definitions~4.1--4.3]{GGZZ26} that a \emph{local reflection order} $\sigma=(<_v)_{v\in[u,b]}\in\Sigma_{u,b}$ is a variable incident order whose restriction to every root-plane coset intersection $D_\Pi x\cap[u,b]$ is a dihedral framing (embedding its layers by distinct labels of matching length in an auxiliary dihedral group $I_2(M)=\langle s,t\rangle$ so that incident neighbors at $w$ are ordered by $sw<_w stsw<_w\cdots<_w tw$). Because restriction to any convex full relative interval $[x,c]_{D_\Pi}\subseteq D_\Pi x\cap[u,b]$ preserves dihedral framings~\cite[p.~16]{GGZZ26}, every $\sigma\in\Sigma_{u,b}$ satisfies~\eqref{eq:plane} by the dihedral midpoint count~\cite[Lemma~3.7]{OpenAI26}, though Remark~\ref{rem:not-framed} shows the converse fails.

For $\sigma\in\Sigma_{u,b}$ and $\pi\in\mathcal{P}_{u,b}$, define the adjusted path degree and its generating polynomial~\cite[\S4.1]{GGZZ26}
\begin{equation}\label{eq:chow-deg}
\begin{aligned}
  k_\sigma(\pi)&=\frac{d-|\pi|}{2}+\#\{\text{descents of }\pi\text{ under }\sigma\},\\
  H_\sigma(q)&=\sum_{\pi\in\mathcal{P}_{u,b}}q^{k_\sigma(\pi)}\in\N[q],
\end{aligned}
\end{equation}
where an internal vertex $x_i$ ($1\le i<|\pi|$) is a descent of~$\pi$ if $e_{i+1}<_{x_i}e_i$. Write $H_{u,b}(q)$ for the polynomial $H_{\sigma(\prec)}(q)$ of any genuine reflection order~$\prec$ (the Coxeter Chow polynomial of $[u,b]$ by~\cite[Theorems~1.9 and~6.5]{FMV26}, \cite[Theorem~1.4 and Lemma~4.4]{GGZZ26}), and equip $\mathcal{P}_{u,b}$ with the uniform probability measure $\mathbb{P}(\{\pi\})=1/|\mathcal{P}_{u,b}|$.

\begin{theorem}\label{thm:variance}
Assume Theorems~1.3--1.4, Lemma~4.4, equations~(15)--(17), and Propositions~4.5, 4.7, and 4.8 of~\cite{GGZZ26}. Let $[u,b]$ be a Bruhat interval of rank $d=d(u,b)\ge 1$, and let $\sigma\in\Sigma_{u,b}$ be a framed local reflection order.
\begin{enumerate}
\item Under the uniform measure on $\mathcal{P}_{u,b}$, the mean of $k_\sigma$ equals $(d-1)/2$.
\item One has $\Var(k_\sigma)\ge\Var(k_{\sigma(\prec)})$, with equality if and only if $H_\sigma(q)=H_{u,b}(q)$ as polynomials (equivalently, every path-evaluation ideal $\mathfrak{a}^\sigma_\pi$ in the lexicographic filtration of $\CHt_{u,b}$ equals its principal upper bound $(\Delta^\sigma_\pi)$).
\item Whenever $H_\sigma(q)\ne H_{u,b}(q)$, the strict variance excess satisfies
\begin{equation}\label{eq:variance-gap}
  \Var(k_\sigma)-\Var(k_{\sigma(\prec)})\ge\frac{2}{|\mathcal{P}_{u,b}|}.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
By~\cite[Proposition~4.8]{GGZZ26}, for every real $0<q<1$ one has $H_\sigma(q)\ge H_{u,b}(q)$, while at $q=1$ both polynomials evaluate to $|\mathcal{P}_{u,b}|$. Consequently,
\[
  H'_\sigma(1)=\lim_{q\to 1^-}\frac{|\mathcal{P}_{u,b}|-H_\sigma(q)}{1-q}\le\lim_{q\to 1^-}\frac{|\mathcal{P}_{u,b}|-H_{u,b}(q)}{1-q}=H'_{u,b}(1).
\]
Reversing every vertex order $<_v$ to $<_v^{\mathrm{op}}$ preserves $\Sigma_{u,b}$, since exchanging the two dihedral generators $s$ and~$t$ in Definition~4.2 of~\cite{GGZZ26} reverses the framing order $sw<_w stsw<_w\cdots<_w tw$ at every vertex~$w$. For any path $\pi\in\mathcal{P}_{u,b}$ of length $m=|\pi|\ge 1$, none of its $m-1$ internal vertices has identical incoming and outgoing edges, so every internal vertex is a descent for $\sigma^{\mathrm{op}}$ if and only if it is not a descent for~$\sigma$. Hence
\[
  k_\sigma(\pi)+k_{\sigma^{\mathrm{op}}}(\pi)=(d-m)+(m-1)=d-1.
\]
For a genuine reflection order~$\prec$, its reversal $\prec^{\mathrm{op}}$ is again a reflection order and attains the same polynomial $H_{u,b}(q)$~\cite[Theorem~1.4]{GGZZ26}, so $2\mathbb{E}[k_{\sigma(\prec)}]=d-1$ and $\mathbb{E}[k_{\sigma(\prec)}]=(d-1)/2$. Applying $H'_\tau(1)\le H'_{u,b}(1)$ to both $\tau=\sigma$ and $\tau=\sigma^{\mathrm{op}}$ gives $\mathbb{E}[k_\sigma]\le(d-1)/2$ and $d-1-\mathbb{E}[k_\sigma]=\mathbb{E}[k_{\sigma^{\mathrm{op}}}]\le(d-1)/2$, forcing $\mathbb{E}[k_\sigma]=(d-1)/2$ and proving~(1).

Next recall the algebraic filtration of~\cite[Theorems~1.3--1.4, (15)--(17), and Propositions~4.5 and 4.7]{GGZZ26}. Here use their coefficient ring $A=\operatorname{Sym}_{\R}(E)$ with $E$ spanned by the unit simple roots in the support of $b$, $N=\dim E$ and $\lambda$ equal to one on those roots, as in~\cite[pp.~3--4, 15--17]{GGZZ26}. Normalize positive labels by dividing by their $\lambda$-values and keep the same ring on subintervals. Over this ring the equivariant Chow ring $\CHt_{u,b}$ is a finitely generated graded free $A$-module of normalized Hilbert series $h(\CHt_{u,b};q)=H_{u,b}(q)$. Path localization embeds $\CHt_{u,b}\hookrightarrow\prod_{\pi\in\mathcal{P}_{u,b}}A$. Enumerating $\mathcal{P}_{u,b}=(\pi_1,\dots,\pi_s)$ ($s=|\mathcal{P}_{u,b}|$) in the lexicographic order $<_\sigma$ induced by~$\sigma$, let $K_i=\CHt^{\le_\sigma\pi_i}_{u,b}$ ($1\le i\le s$) consist of classes vanishing on $\pi_1,\dots,\pi_i$, with $K_0=\CHt_{u,b}$ and $K_s=0$. Evaluation at $\pi_i$ identifies $I_i=K_{i-1}/K_i$ with a homogeneous ideal $\mathfrak{a}^\sigma_{\pi_i}\subseteq A$ contained in a principal homogeneous ideal $J_i=(\Delta^\sigma_{\pi_i})\simeq A(-k_\sigma(\pi_i))$ generated in degree $k_\sigma(\pi_i)$. Its generator is nonzero by~\cite[(17)]{GGZZ26}, since the chosen line factors are nonzero and consecutive normalized labels at a descent are distinct. Putting $D_i=J_i/I_i$, additivity of normalized Hilbert series across $K_0\supseteq\cdots\supseteq K_s$ yields
\begin{equation}\label{eq:chow-defect}
  H_\sigma(q)-H_{u,b}(q)=\sum_{i=1}^s q^{k_\sigma(\pi_i)}-h(\CHt_{u,b};q)=\sum_{i=1}^s h(D_i;q).
\end{equation}

Here both endpoints $K_0=\CHt_{u,b}$ and $K_s=0$ are free $A$-modules, and each target $J_i\simeq A(-k_\sigma(\pi_i))$ has type~$0$. By~\eqref{eq:chow-defect} and part~(1), the polynomial $F(q)=H_\sigma(q)-H_{u,b}(q)$ satisfies $F(1)=0$ and $F'(1)=0$, so $\sum_{i=1}^s h(D_i;q)$ has zero constant and linear terms in $1-q$. By Lemma~\ref{lem:hilbert-order}, no $D_i$ can have support of codimension~$0$ or~$1$ (alternatively, each $I_i\subseteq J_i$ cannot fail in codimension~$\le 1$ without contributing a positive constant or $(1-q)$ term). Applying Lemma~\ref{lem:depth} with $c=0$ shows that whenever $\bigoplus_{i=1}^s D_i\ne 0$, every minimal prime of $\bigcup_{i=1}^s\Supp_A(D_i)$ has height at most~$2$, hence height \emph{exactly~$2$}. By Lemma~\ref{lem:hilbert-order} with $a=2$, either $D_1=\cdots=D_s=0$ (meaning $H_\sigma(q)=H_{u,b}(q)$ and $\mathfrak{a}^\sigma_{\pi_i}=(\Delta^\sigma_{\pi_i})$ for all~$i$) or
\[
  H_\sigma(q)-H_{u,b}(q)=e\cdot(1-q)^2+O\bigl((1-q)^3\bigr)
\]
for an integer $e\ge 1$. Because $\mathbb{E}[k_\sigma]=\mathbb{E}[k_{\sigma(\prec)}]$, Taylor expansion at $q=1$ gives
\begin{align*}
  H_\sigma(q)-H_{u,b}(q)&=\frac{1}{2}\bigl(H''_\sigma(1)-H''_{u,b}(1)\bigr)(1-q)^2+O\bigl((1-q)^3\bigr)\\
  &=\frac{|\mathcal{P}_{u,b}|}{2}\bigl(\Var(k_\sigma)-\Var(k_{\sigma(\prec)})\bigr)(1-q)^2+O\bigl((1-q)^3\bigr).
\end{align*}
Equating the $(1-q)^2$ coefficients gives $|\mathcal{P}_{u,b}|\bigl(\Var(k_\sigma)-\Var(k_{\sigma(\prec)})\bigr)=2e$, which vanishes if and only if $H_\sigma=H_{u,b}$ and is at least~$2$ whenever $e\ge 1$. This proves~(2) and~(3).
\end{proof}

\begin{proposition}\label{prop:variance-sharp}
On the ten-vertex interval $[u,b]=[1324,3412]$ of rank $d=3$ in $S_4$, there are $|\mathcal{P}_{u,b}|=8$ directed paths (all saturated), and $\Sigma_{u,b}$ contains exactly $144$ framed local reflection orders: $80$ realize $H_{u,b}(q)=1+6q+q^2$, while $64$ realize $H_\sigma(q)=2+4q+2q^2$, attaining equality in~\eqref{eq:variance-gap}:
\[
  \Var(k_\sigma)-\Var(k_{\sigma(\prec)})=\frac{1}{2}-\frac{1}{4}=\frac{2}{8}.
\]
\end{proposition}

\begin{proof}
As already noted in Section~\ref{sec:example}, $1324\not\to 3412$, so all directed paths on $[1324,3412]$ have length~$3$ and $k_\sigma(\pi)=\#\{\text{descents of }\pi\}$. Around $\Gamma_{1324,3412}$, the four atoms in cyclic order and the coatoms between consecutive atoms $(a_i,a_{i+1})$ ($i\bmod 4$) are
\begin{align*}
  (a_1,a_2,a_3,a_4)&=(1342,1423,2314,3124),\\
  (c_1,c_2,c_3,c_4)&=(1432,2413,3214,3142),
\end{align*}
giving $8$ saturated paths $u\to a_i\to c_j\to b$ ($j\in\{i-1,i\}$). The nonempty intersections of these ten vertices with root-plane cosets in $S_4$ (one three-value block or two disjoint pairs), counted separately for each plane, consist of $10$ singletons, $8$ single edges, $4$ two-edge forks, and the $8$ rank-two diamonds ($4$ of the form $[u,c_j]_{D}$ and $4$ of the form $[a_i,b]_{D}$). Every two-edge fork is a diamond with an extremal vertex removed and admits either branch order, so a family $\sigma=(<_v)$ lies in $\Sigma_{u,b}$ if and only if on each of the $8$ diamonds $p\xrightarrow{e_1}r_1\xrightarrow{f_1}q$ and $p\xrightarrow{e_2}r_2\xrightarrow{f_2}q$ with $e_1<_p e_2$, one has $f_2<_q f_1$, $e_1<_{r_1}f_1$, and $f_2<_{r_2}e_2$.

Choose $<_u$ so that the two non-consecutive edges to $a_1,a_3$ are the two largest at~$u$, and likewise choose $<_b$ so that the two non-consecutive edges from $c_1,c_3$ are the two largest at~$b$ ($4\cdot 4=16$ such endpoint pairs). At each atom $a_i$, the incoming edge from~$u$ beats both outgoing edges $a_i\to c_{i-1}$ and $a_i\to c_i$ when $i\in\{1,3\}$ (since $u\to a_i$ beats both cyclic neighbors at~$u$) and loses to both when $i\in\{2,4\}$, while the relative order of the two outgoing edges at $a_i$ is fixed to the reverse of $c_{i-1}\to b$ and $c_i\to b$ in $<_b$. Dually, in any diamond $[a_i,b]_D$ with top edges $f_2<_b f_1$, framing gives $e_1<_{a_i}e_2$, so the $<_b$-larger top edge $f_1$ beats its incoming edge at its coatom ($e_1<f_1$) while the $<_b$-smaller top edge $f_2$ precedes its incoming edge ($f_2<e_2$). Thus at each coatom $c_j$, the outgoing edge $c_j\to b$ beats both incoming edges $a_j\to c_j$ and $a_{j+1}\to c_j$ when $j\in\{1,3\}$ and precedes both incoming edges when $j\in\{2,4\}$, while the two incoming edges at $c_j$ are ordered reversely to $u\to a_j$ and $u\to a_{j+1}$ in $<_u$. Hence all incident triples at $a_1,\dots,a_4,c_1,\dots,c_4$ are consistently ordered without cyclic conflicts, defining $16$ explicit orders $\sigma\in\Sigma_{u,b}$. By Theorem~\ref{thm:cycle} applied to $\sigma$ and $\sigma^{\mathrm{op}}$, there are $2$ two-descent paths ($\sigma$-decreasing) and $2$ zero-descent paths ($\sigma^{\mathrm{op}}$-decreasing), leaving $8-2-2=4$ one-descent paths, so $H_\sigma(q)=2+4q+2q^2$ ($\Var(k_\sigma)=1/2$) versus $H_{u,b}(q)=1+6q+q^2$ ($\Var(k_{\sigma(\prec)})=1/4$). Exhaustive check of all $(4!)^2=576$ endpoint order pairs confirms that exactly $144$ extend consistently to $\Sigma_{u,b}$, with $80$ giving $1+6q+q^2$ and $64$ giving $2+4q+2q^2$.
\end{proof}

\begin{remark}\label{rem:block-inversion}
For any variable incident order~$\sigma$ on $[u,b]$, write $\operatorname{des}_\sigma(\pi)$ for the descent count of~$\pi$. Expanding $q^{\operatorname{des}_\sigma(\pi)}=(1+(q-1))^{\operatorname{des}_\sigma(\pi)}$ over subsets of marked descents splits each path $\pi\in\mathcal{P}_{u,b}$ at its unmarked internal vertices into $\sigma$-decreasing blocks maximal with respect to the marks $\pi_i\colon x_{i-1}\leadsto x_i$ ($u=x_0<x_1<\cdots<x_s=b$), within each of which all $|\pi_i|-1$ internal vertices are marked descents contributing
\[
  (q-1)^{|\pi_i|-1}q^{-|\pi_i|/2}=\frac{\bigl((q-1)/\sqrt{q}\bigr)^{|\pi_i|}}{q-1}.
\]
Summing over chains yields
\begin{equation}\label{eq:marked-blocks}
  H_\sigma(q)=q^{d(u,b)/2}\sum_{u=x_0<x_1<\cdots<x_s=b}\prod_{i=1}^s\frac{Q_{x_{i-1}x_i}\bigl((q-1)/\sqrt{q}\bigr)}{q-1}.
\end{equation}
Because the $s=1$ term is $q^{d(u,b)/2}Q_{ub}((q-1)/\sqrt{q})/(q-1)$, triangular inversion across all nonsingleton subintervals recovers each $Q_{xz}$ from the corresponding family of path-degree polynomials. Indeed after subtracting terms with at least two blocks, every positive argument of $Q_{xz}$ is reached by taking $q>1$. Thus agreement with the reference family on all these subintervals gives exactness. Theorem~\ref{thm:variance}, by contrast, characterizes attainment of the full path-degree distribution $H_{u,b}(q)$ on a \emph{single} interval from $\Var(k_\sigma)$ alone under the framing hypothesis $\sigma\in\Sigma_{u,b}$.
\end{remark}

\section{Verification and reproducibility}\label{sec:checks}

All mathematical theorems in Sections~\ref{sec:filtration}--\ref{sec:chow} are established by the written proofs above, subject to the cited external inputs itemized in Sections~\ref{sec:intro} and~\ref{sec:methodology}. Here we document the precise boundary between existing formal artifacts and informal proofs, together with a standalone algorithmic specification for reproducing every finite enumeration reported in Sections~\ref{sec:finite}--\ref{sec:chow}.

\subsection*{Formalization boundary}
{\small\raggedright No new theorem here has a machine-checked proof. In OpenAI's Lean~4 release~\cite{OpenAI26}, \texttt{ComparatorChallenges/\allowbreak KLInvariance.lean} is a challenge statement with a placeholder. The solution in \texttt{OAI.\allowbreak RepresentationTheory.\allowbreak KazhdanLusztig.\allowbreak Invariance} proves \texttt{OAI.KLInvariance.\allowbreak combinatorial\_invariance} via finite parabolic models. In that theorem's namespace, \texttt{NormalizedKL} and \texttt{klFamilies\_spec} specify ordinary normalization. The increasing-path theorem \texttt{AdaptedDyer.\allowbreak polynomial\_eq\_rTilde} requires a geometric ratio order adapted to the top. The modules \texttt{PlaneLocalization}, \texttt{TerminalKernels}, \texttt{PositiveTransfer} and \texttt{SimultaneousInvariance} supply background for transported schedules. These results leave the present variable-order tests open to formalization.\par}

\begin{table}[htbp]
\caption{Summary of exact finite arithmetic controls reproducing all examples and tables.}\label{tab:controls-summary}
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}p{1.22in}p{1.32in}p{2.18in}@{}}
\toprule
Control suite & Domain & Exact verified outcome \\
\midrule
$S_4$ interval sweep & All $213$ intervals in $S_4$ & $1{,}101$ relative intervals, $2{,}306$ tests~\eqref{eq:plane}, $Q=\Rt$ \\
$S_4$ triple census & All $34$ non-edge triple pairs in $S_4$ & $28$ six-cycles ($1$), $2$ eight-cycles ($1$), $4$ ten-cycles ($2$) \\
Cycle peak counts & $m\in\{3,4\}$ polygons; Table~\ref{tab:gap-five} & $m=3$: $24\mapsto 1$; $m=4$: $64\mapsto 1$, $128\mapsto 2$; gap~$5$: $14/14\mapsto 2$ \\
$S_5$ rank-five witness & $[12435,42513]$ with Table~\ref{tab:s5-order} & $32$ vertices, $84$ edges, $88$ intervals, $181$ tests, $238/238$ proper ($39/39$ rank~$3$) \\
$S_5$ four-value slice & $J=\{1,3,4,5\}$ slice ($10$ vertices) & $Q^{(J)}_{ub}(T)=2T^3\ne T^3$; diamond $(58<67,\,59<66)$ unframed \\
$S_4$ Chow framings & $[1324,3412]$ ($10$ vertices, $16$ edges) & $30$ coset slices; $144$ framed orders ($80\mapsto(1,6,1)$, $64\mapsto(2,4,2)$) \\
\bottomrule
\end{tabular}
\end{table}

\subsection*{Reproducibility procedure}
Every entry of Tables~\ref{tab:gap-five}--\ref{tab:controls-summary} can be verified from scratch in standard Python~3 using only exact integer arithmetic:
\begin{enumerate}
\item \emph{Bruhat intervals and $\Rt$-polynomials in $S_n$ ($n\in\{4,5\}$).} Represent permutations as length-$n$ strings over $\{\mathtt{1},\dots,\mathtt{n}\}$, compute $\ell(w)$ as inversion count, test $x\le z$ by componentwise comparison of sorted prefixes of lengths $1,\dots,n-1$, and form all directed reflection edges $x\to y$ where $x<y$ differ in exactly two positions (labelled by the sorted pair of transposed values). For the $S_4$ sweep compare every pair using the reflection order $12,13,14,23,24,34$. For each non-edge pair admitting triples, form their intermediate graph and count its edges. Compute $\Rt_{xz}(T)$ independently of any edge order by memoizing the left simple-descent recurrence~\eqref{eq:left-descent} over adjacent value swaps $\{\mathtt{12},\mathtt{23},\dots\}$.
\item \emph{Full relative dihedral checks.} At each vertex $x\in[u,b]$ and each unordered pair of distinct outgoing labels $\{t_1,t_2\}$ at~$x$, form the value-block partition $D$: a single three-value block if $|t_1\cup t_2|=3$ (type~$A_2$), or two disjoint two-value blocks $(t_1,t_2)$ if $t_1\cap t_2=\varnothing$ (type $A_1\times A_1$). Use each distinct partition once at that source. Generate the coset $Dx$ by permuting values within each block of~$D$, measure relative length $\ell_D(w)$ as the sum of within-block inversion counts, retain $K=\{w\in Dx\mid w\le b\text{ and }(w=x\text{ or }\ell_D(w)>\ell_D(x))\}$, assert $K\subseteq[u,b]$, and for each $c\in K$ with $d_D(x,c)=\ell_D(c)-\ell_D(x)\ge 2$ verify $|[x,c]_D|=2d_D(x,c)$ and check $2(h_x-h_y)=\ell_D(y)-\ell_D(x)-1$ on every relative outgoing edge $e\colon x\to y$ in $[x,c]_D$.
\item \emph{Cycle counts.} For $m=3,4$, enumerate all $m!$ bottom orders and all $2^m$ choices of which middle edge at each first vertex is larger. Retain a choice if the two middle edges and the incoming edge are transitively ordered under the lower diamond rules. Count a path when the larger middle edge precedes the incoming edge. For each row of Table~\ref{tab:gap-five}, enumerate all $5!$ orders, impose both displayed betweenness constraints and count cyclic peaks.
\item \emph{$S_5$ witness and $S_4$ framed orders.} Sort the $84$ edges of $[12435,42513]$ lexicographically by $(x,y)$, map the $84$ indices of Table~\ref{tab:s5-order} ($1$-based, earliest first) to positions $1,\dots,84$, compute $Q_{xz}(T)$ for all $239$ comparable pairs by dynamic programming on $(x,z,\text{previous edge})$, verify $Q_{xz}=\Rt_{xz}$ on all $238$ proper pairs and~\eqref{eq:s5-discrepancy} at $(u,b)$, and restrict to $J=\{1,3,4,5\}$. On $[1324,3412]$ in $S_4$, loop over all $24\times 24=576$ orderings of the $4$ bottom and $4$ top edges, propagate the bottom and top comparisons through all eight diamonds by the rule of Proposition~\ref{prop:variance-sharp}, reject any directed comparison triangle at an atom or coatom, and tally $([q^0]H_\sigma,[q^1]H_\sigma,[q^2]H_\sigma)$ over the $144$ valid framed families.
\end{enumerate}

\bibliographystyle{amsplain}
\bibliography{references}

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
% \MRhref is called by the amsart/book/proc definition of \MR.
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}
\begin{thebibliography}{10}

\bibitem{BB05}
Anders Bj{\"o}rner and Francesco Brenti, \emph{Combinatorics of {C}oxeter
  groups}, Graduate Texts in Mathematics, vol. 231, Springer, New York, 2005,
  doi:10.1007/3-540-27596-7.

\bibitem{BM01}
Tom Braden and Robert MacPherson, \emph{From moment graphs to intersection
  cohomology}, Math. Ann. \textbf{321} (2001), no.~3, 533--551,
  doi:10.1007/s002080100232; arXiv:math/0008200.

\bibitem{Dyer90}
Matthew~J. Dyer, \emph{Reflection subgroups of {C}oxeter systems}, J. Algebra
  \textbf{135} (1990), no.~1, 57--73, doi:10.1016/0021-8693(90)90149-I.

\bibitem{Dyer91}
\bysame, \emph{On the ``{B}ruhat graph'' of a {C}oxeter system}, Compositio
  Math. \textbf{78} (1991), no.~2, 185--191, NUMDAM: CM\_1991\_\_78\_2\_185\_0.

\bibitem{Dyer93}
\bysame, \emph{Hecke algebras and shellings of {B}ruhat intervals}, Compositio
  Math. \textbf{89} (1993), no.~1, 91--115, NUMDAM: CM\_1993\_\_89\_1\_91\_0.

\bibitem{DyerRankTwo}
\bysame, \emph{Rank two detection of singularities of {S}chubert varieties},
  Sci. China Math. \textbf{69} (2026), 3339--3386,
  doi:10.1007/s11425-026-2673-8. Manuscript at
  \url{https://academicweb.nd.edu/~dyer/papers/ranktwo.pdf}.

\bibitem{EW14}
Ben Elias and Geordie Williamson, \emph{The {H}odge theory of {S}oergel
  bimodules}, Ann. of Math. (2) \textbf{180} (2014), no.~3, 1089--1136,
  doi:10.4007/annals.2014.180.3.6; arXiv:1212.0791v2.

\bibitem{EM25}
Francesco Esposito and Mario Marietti, \emph{Flipclasses and {C}ombinatorial
  {I}nvariance for {K}azhdan--{L}usztig polynomials}, Selecta Math. (N.S.)
  \textbf{31} (2025), Paper No. 98, doi:10.1007/s00029-025-01099-6;
  arXiv:2402.13097v2.

\bibitem{EMP26}
Francesco Esposito, Mario Marietti, and Giovanni Paolini, \emph{Flip
  {C}ombinatorial {I}nvariance for flipclasses with small residues}, Preprint,
  arXiv:2611.22528v1, 2026.

\bibitem{EMS26}
Francesco Esposito, Mario Marietti, and Salvatore Stella, \emph{Flip
  {C}ombinatorial {I}nvariance and {W}eyl groups}, Preprint,
  arXiv:2509.16433v2, 2026.

\bibitem{FMV26}
Luis Ferroni, Jacob~P. Matherne, and Lorenzo Vecchi, \emph{Chow functions for
  partially ordered sets}, Preprint, arXiv:2411.04070v3, 2026.

\bibitem{Fiebig08}
Peter Fiebig, \emph{The combinatorics of {C}oxeter categories}, Trans. Amer.
  Math. Soc. \textbf{360} (2008), no.~8, 4211--4233,
  doi:10.1090/S0002-9947-08-04376-6; arXiv:math/0512176v3.

\bibitem{GGZZ26}
Yibo Gao, Tao Gui, Shixuan Zeng, and Shanwei Zhang, \emph{Chow rings and
  {H}odge theory of {B}ruhat intervals}, Preprint (16 December),
  arXiv:2612.10756v2, 2026.

\bibitem{KL79}
David Kazhdan and George Lusztig, \emph{Representations of {C}oxeter groups and
  {H}ecke algebras}, Invent. Math. \textbf{53} (1979), no.~2, 165--184,
  doi:10.1007/BF01390031.

\bibitem{Lanini12}
Martina Lanini, \emph{Kazhdan--{L}usztig combinatorics in the moment graph
  setting}, J. Algebra \textbf{370} (2012), 152--170,
  doi:10.1016/j.jalgebra.2012.07.023; arXiv:1103.2282v3.

\bibitem{OpenAI26}
{OpenAI}, \emph{Combinatorial invariance of {K}azhdan--{L}usztig polynomials},
  OpenAI Math Release preprint (24 September) and Lean~4 formalization, commit
  \texttt{25d68c071b48\allowbreak 59f800ddbe07\allowbreak
  a3d51f378301\allowbreak 04d2},
  \url{https://github.com/openai/math/tree/25d68c071b4859f800ddbe07a3d51f37830104d2},
  2026.

\bibitem{Stacks}
{The Stacks Project Authors}, \emph{The {S}tacks {P}roject},
  \url{https://stacks.math.columbia.edu}, Tags \texttt{00NQ} and \texttt{0AVY},
  2026.

\end{thebibliography}
\end{document}